\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.02in,textheight=8.82in,centering]{geometry}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[hidelinks,bookmarksdepth=1,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Near Equality and Periodic Tunneling in the One-Dimensional Lieb-Thirring Inequality},
  pdfauthor={Shiwei Chen}}
\allowdisplaybreaks[2]
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Dir}{\mathrm D}
\newcommand{\defect}{\mathcal D}
\newcommand{\mix}{\mathcal T}
\newcommand{\per}{\mathrm{per}}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\dd}{\,dx}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title[Near equality and periodic tunneling]{Near Equality and Periodic Tunneling in the
One-Dimensional Lieb--Thirring Inequality}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}

\urladdr{https://orcid.org/0009-0001-2523-700X}
\date{December 19, 2026}

\begin{document}
\begin{abstract}
For $1/2<\gamma<3/2$ we characterize near equality in the full
one-dimensional Lieb--Thirring inequality for scalar potentials. A small
deficit forces approximation by separated solitary wells, with a power
rate independent of their number and relative depths. We compare the
entire negative spectrum with the well scales and give a sharp converse.
A common truncation radius precludes a square-root norm bound when
$\gamma>5/6$. For unit-period potentials of prescribed cost $m$, the
least relative deficit is asymptotic to
$4\gamma c_\infty^4 T e^{-2T}$, where $T=(L_*m)^{1/(2\gamma)}$
and $c_\infty$ is the tail amplitude of the normalized unit orbital.
We compute the next coefficient and prove strictness for stationary
potentials. At $\gamma=1$ we obtain stability of mixed fermionic states
in kinetic energy. At $\gamma=1/2$ the optimized periodic gap is
asymptotic to $m e^{-m}$, also for positive measures.
\end{abstract}
\maketitle

\section{Main results}\label{sec:intro}

A single attractive well attains the sharp inequality on the line. Many
distant wells can come arbitrarily close, even when each carries a
vanishing fraction of the spectral moment. How much of the geometry of
such a potential can one recover from the moment alone? A second
question concerns a periodic medium. For a prescribed cost per period,
how close to equality can one come by varying the entire potential?

Throughout the interior problem let $1/2<\gamma<3/2$ and put
\[
 \sigma=\gamma-\tfrac12,\quad p=1+\sigma,\quad r=1/\sigma,\quad
 q=1+r=p/\sigma,\quad \alpha=2\gamma=2p-1,
\qquad
 L_*=\frac{D}{b},
\]
where $D=\sigma^\sigma/p^p$ and $b=\int_{-1}^1(1-s^2)^\sigma\,ds$.
All constants $c,C>0$ may depend on $\gamma$. Our potentials $W$ are
scalar and nonnegative. On the line write
\[
 H_W=-\partial_x^2-W,\qquad M=\int_{\R}W^p\dd,\qquad
 S(W)=\Tr(H_W)_-^\gamma,\qquad \delta=1-\frac{S(W)}{L_*M},
\]
with $0<M<\infty$. The negative part is positive. The negative
eigenvalues are $-k_j^2$ in order of decreasing $k_j>0$, repeated
with multiplicities. Thus $S(W)=\sum_j k_j^\alpha$.

\subsection{The geometry of near equality}
For $a>0$, $y\in\R$, set
\[
 Q_{a,y}(x)=q a^2\sech^2(ra(x-y)),\qquad
 J_{a,y}(R)=[y-R/a,y+R/a].
\]
An \emph{$R$-train} is a finite sum
$F=\sum_j Q_{a_j,y_j}\ind_{J_{a_j,y_j}(R)}$ with pairwise disjoint
interval interiors. Only the radius in the coordinate $a_j(x-y_j)$
is common. We impose no bound on the number or the ratios of the scales.
Our error is the relative $p$-th power
\[
 d_R(W)=\inf_{F\ \text{an }R\text{-train}} M^{-1}\int_{\R}|W-F|^p\dd.
\]

\begin{mainthm}[Full spectral moment]\label{thm:A}
Let $N=\lceil 10^8q\rceil$. There exists $h_0=h_0(\gamma)>0$ such that
for every $0<h<h_0$, with $R=\log(1/h)$,
\begin{equation}\tag{1}\label{eq:forward}
 \delta\le h^N\quad\Longrightarrow\quad
 \exists\,R\text{-train } F\quad\text{with}\quad
 \int |W-F|^p\dd\le hM .
\end{equation}
Conversely, for every $R\ge2$,
\begin{equation}\tag{2}\label{eq:back}
 0\le\delta\le C_\gamma\big(e^{-2R}+d_R(W)\big).
\end{equation}
Neither $2$ in the exponential nor the power $1$ of $d_R$ can be
increased uniformly. For the train in \eqref{eq:forward}, arrange
the $a_j$ in decreasing order and pad both lists by zeros. Then
\begin{equation}\tag{2a}\label{eq:lists}
 \sum_{j\ge1}|k_j^\alpha-a_j^\alpha|\le C_\gamma h^{1/p} M .
\end{equation}
\end{mainthm}

In particular $\delta_n\to0$ is equivalent to $d_{R_n}(W_n)\to0$
for some $R_n\to\infty$. The comparison in \eqref{eq:lists} includes
the sum of all remaining small levels. It does not identify their
eigenfunctions.

\begin{example}[Vanishing largest share]\label{ex:many}
Take $n$ unit wells with radius $n$ and spacing $3n$. By
\eqref{eq:back}, $\delta\le Ce^{-2n}$, while $M\asymp n$ and
$k_1^2\le\|W\|_\infty\le q$. Every fixed number of levels carries
a vanishing share. This persists after dilation to $M=1$, since
$W(x)\mapsto t^2 W(tx)$ multiplies both cost and moment by $t^\alpha$.
One may also use a well of scale $n$ and $\lceil n^{2\alpha}\rceil$
of scale one, on disjoint cores of radius $n$ in their own units.
Then $k_1^2\asymp n^2$ by a trial on the deep well, yet
$k_1^\alpha/M\to0$.
\end{example}

\begin{mainthm}[Obstruction for a common radius]\label{thm:B}
Suppose that, along every sequence with positive deficit tending to
zero, one can choose $R\to\infty$ and $R$-trains with
$\|W-F\|_p/\|W\|_p=O(\delta^\beta)$. Necessarily
\[
 \beta\le\min\left\{\frac12,\frac{1}{1+3\sigma}\right\}.
\]
In particular the square-root bound fails for $\gamma>5/6$, even
with adaptive choice of the common radius. In the specific implication
\eqref{eq:forward} every admissible exponent $N$ satisfies $N\ge5$.
\end{mainthm}

The second obstruction comes from three wells. Two comparable wells
constrain the radius, while a distant and much deeper well makes the
cost of cutting at that radius visible. The argument leaves open what
is possible with separately chosen radii.

\subsection{Optimizing over a period}
Let $S_{\Dir}(0,n)$ denote the Dirichlet moment for $H_W$ on $(0,n)$.
For unit-period $W$ define
\[
 m=\int_0^1 W^p\dd,\qquad s(W)=\lim_{n\to\infty}\frac{S_{\Dir}(0,n)}n,
 \qquad G_\gamma(m)=\inf_{\int_0^1 W^p=m}
       \left(1-\frac{s(W)}{L_*m}\right).
\]
The limit equals the normalized Bloch average. For period $P$ the
invariant cost is $P^\alpha\int_0^P W^p\dd$. Write $G=G_\gamma$ and
\[
 T=(L_*m)^{1/\alpha},\qquad
 u(x)=\frac{\sech^\sigma(rx)}{\|\sech^\sigma(r\,\cdot)\|_2},\qquad
 c_\infty=\lim_{x\to\infty}e^x u(x),\qquad
 \rho=c_\infty^2=\frac{2^{2\sigma}r}{\mathrm B(1/2,\sigma)} .
\]
Here $\mathrm B$ is the beta function. With $\psi=\Gamma'/\Gamma$
the logarithmic derivative of the gamma function, put
\[
 \rho_0=\sigma\rho\left(\psi(1)+\psi(1+2\sigma)-\psi(\sigma)
                   -\psi(1-\sigma)-1/\sigma\right).
\]

\begin{mainthm}[Periodic tunneling and stationary strictness]\label{thm:C}
For $m>0$ one has $G(m)\ge c\exp[-C(1+m^{1/\alpha})]$. As
$m\to\infty$, for some $c>0$,
\begin{equation}\tag{3}\label{eq:periodic}
 G(m)=\alpha\big(2T\rho^2-(\alpha-1)\rho^2-2\rho\rho_0\big)e^{-2T}
            +O(e^{-(2+c)T}).
\end{equation}
In particular $G(m)\sim2\alpha c_\infty^4 T e^{-2T}$ and
$-\log G(m)/T\to2$.

More generally, let $m_i=\int_i^{i+1} W^p\dd$ have limiting average
$\mu\in(0,\infty)$ over $0\le i<n$. If $B\ge1$ satisfies
\[
 \limsup_n n^{-1}\sum_{i<n} m_i\ind_{\{m_i>B\}}\le c_\gamma\mu
\]
for a sufficiently small $c_\gamma>0$, then
\begin{equation}\tag{4}\label{eq:tail}
 \limsup_n\frac{S_{\Dir}(0,n)}{L_*\sum_{i<n}m_i}
 \le 1-\exp\left[-C_\gamma\left(1+B^{1+1/\alpha}/\mu\right)\right].
\end{equation}
For integer-stationary $W$ with $0<\mathbb E m_0<\infty$ the quotient
has limsup strictly below one almost surely on $\{\mu>0\}$. The gap
may depend on the invariant component.
\end{mainthm}

\subsection{Kinetic energy and endpoints}
Fix once and for all a smooth nonincreasing $\chi\colon\R\to[0,1]$
equal to one on $(-\infty,0]$ and zero on $[1,\infty)$. For $R\ge2$
write
\begin{equation}\tag{5}\label{eq:cutoff}
 \chi_R(t)=\chi(|t|-R+1),\qquad
 v_{a,y,R}(x)=\frac{\sqrt a\,(\chi_R u)(a(x-y))}{\|\chi_R u\|_2}.
\end{equation}
Thus the transition has width one in orbital coordinates. Let $P_F$
be the orthogonal projection onto these orbitals for an $R$-train $F$.
In the next statement $u=(2/\pi)^{1/2}\sech^{1/2}(2x)$.

\begin{mainthm}[Mixed states at $\gamma=1$]\label{thm:D}
Let $0\le\Gamma\le I$ be trace class on $L^2(\R)$, with density
$\rho_\Gamma$ and kinetic energy
$\mathcal K=\|\partial_x\sqrt\Gamma\|_{\HS}^2\in(0,\infty)$.
Set $K_0=\pi^2/4$ and
$\varepsilon=1-K_0\int\rho_\Gamma^3\dd/\mathcal K$. Then
$\varepsilon\ge0$. For every sufficiently small $\eta>0$ with
$\varepsilon\le\eta$ there is a train with
$R=N^{-1}\log(1/\eta)$ satisfying
\begin{equation}\tag{6}\label{eq:kinetic}
 \|\partial_x(\sqrt\Gamma-P_F)\|_{\HS}^2
       \le C\eta^{1/(3N)}\mathcal K .
\end{equation}
Conversely, if $R\to\infty$ and the left side is $o(\mathcal K)$,
then $\varepsilon\to0$. Both directions use \eqref{eq:cutoff}.
Allowing arbitrary smooth truncations makes the converse false.
\end{mainthm}

\begin{mainthm}[Endpoints]\label{thm:E}
At $\gamma=1/2$ put $p=\alpha=1$ and $L_*=1/2$. The infima for
nonnegative functions and for positive periodic measures of mass $m$
agree. They satisfy
\begin{equation}\tag{7}\label{eq:half}
 \inf_{0<m\le M_0}G_{1/2}(m)>0\quad(0<M_0<\infty),\qquad
 G_{1/2}(m)\sim m e^{-m}\quad(m\to\infty).
\end{equation}
The stationary strictness conclusion of Theorem~\ref{thm:C} holds
for functions. On the line, atomic profiles do not give an $L^1$ or
total variation version of \eqref{eq:forward}.

At $\gamma=3/2$ one has $G_{3/2}(m)=0$ for every $m>0$. Stationary
strictness and the disjoint solitary approximation fail.
\end{mainthm}

\subsection{Earlier results and scope}
Lieb and Thirring \cite{LT} introduced the moment problem and its
connection to kinetic energy. We refer to \cite{FLW} for the spectral
and variational background. The link with an isoperimetric question
for ovals at moment one appears in \cite{BL}. Matrix estimates and
lifting were developed in \cite{DLL}, and improved universal estimates
in \cite{FHJN}. Read and Schulz \cite{RS} proved the sharp trace
inequality at $\gamma=1$. The sharp constants used here are known.

For a \emph{single} lowest eigenvalue, Carlen, Frank and Lieb
\cite[Theorems 2.2 and 2.6]{CFL} already obtained quadratic stability
in the relevant range of $p$. Leng \cite{Leng} gives a density
formulation. At a prescribed finite spectral cutoff, Frank, Gontier
and Lewin \cite{NLS,FGL} developed the variational theory for
orthonormal functions and proved bubble decomposition
\cite[Theorem 1]{FGL}. Their orthonormal Schr\"odinger analysis
already uses the exponentially small interaction of two distant
optimizers. The bubble decomposition together with the equality
classification accounts for qualitative splitting at fixed rank.
Example~\ref{ex:many} explains why a rank-independent estimate
for the full moment requires a further argument. The periodic
variational framework and equality of the unrestricted optimal
constants are due to \cite[Theorem 1.1]{Periodic}. In
\eqref{eq:periodic} the invariant cost is fixed during optimization. In particular a
calculation for one prescribed array of wells would only give an upper
bound for the gap.

Ito \cite[Theorems 1.1--1.3]{Ito} gives a rank-uniform kinetic
remainder for orthonormal families involving the variance of their
cumulative mass matrix in the local orbital direction, with coefficient
$\pi^4/24$ against the cubed density. For a single orbital that matrix
is scalar and the variance vanishes for every shape. Theorem~\ref{thm:D}
controls the square root of the state itself, allowing fractional
occupations. The metric imposes no trace bound on a diffuse remainder.

The finite matrix method behind the interior proof is described in
\cite{O1,O2,O3}. We specify its role in Section~\ref{sec:action}.
The scalar hypothesis enters through a rank-one matrix field. We use
it to estimate a change of direction after projection to bounded
energies. A local spectral multiplier makes the cost of this projection
independent of the deepest level. The resulting phase equation gives
\eqref{eq:forward}. For \eqref{eq:periodic}, this first approximation
only separates the wells. A second argument compares the Bloch moment
with the isolated levels at the much smaller tunneling scale.
At the half-moment the proof uses a loss in the positive-kernel
averaging of Hundertmark, Lieb and Thomas \cite{HLT}.

\section{The retained action inequality}\label{sec:action}

The form of $H_W$ is closed and bounded below on $H^1(\R)$. Indeed,
interpolate between $L^2$ and $\|f\|_\infty^2\le2\|f\|_2\|f'\|_2$
and apply H\"older to obtain an arbitrarily small relative form bound.
Approximation in $L^p$ by bounded compactly supported potentials gives
compactness of multiplication by $\sqrt W$ from $H^1$ to $L^2$, since
$|\sqrt W-\sqrt V|^2\le|W-V|$. Min--max then gives finite rank
below each strictly negative threshold. A broad tent equal to one on
a fixed interval of positive mass has negative form for sufficiently
long slopes. The eigenfunctions can be chosen real, and their
derivatives are locally absolutely continuous by the equation.

Choose a finite initial list of $n$ levels. Let $K=\diag(k_i)$ and
$U$ be the column of real orthonormal eigenfunctions. The adjoint is
denoted by $^*$. For $w,z\ge0$ write
\[
 Y(w,z)=Dw^p-wz+z^q.
\]
The tangent to $Dw^p$ at $w_0=qz^r$ has slope $z$ and intercept
$-z^q$. Hence $Y\ge0$, and Young's inequality also gives
$Y\ge z^q/2-Cw^p$. Since $1<p<2$, the second derivative along the
segment from $w_0$ to $w$ is at least $Dp(p-1)(w+w_0)^{p-2}$.
Consequently
\begin{align}
 Y(w,z)&\ge c(w+w_0)^{p-2}|w-w_0|^2,\nonumber\\
 \int|w-w_0|^p&\le C\left(\int Y\right)^{p/2}
                     \left(\int(w^p+z^q)\right)^{1-p/2}.
 \label{eq:young}
\end{align}
The product at a common zero is zero. The second line follows by
H\"older with exponents $2/p$ and $2/(2-p)$.

\subsection{A matrix defect with exact scaling}
For real symmetric $B$ impose the condition
\[
 X_s=s^2I-2sB+K^2\ge0\qquad(s\in\R).
\]
The scalar discriminants give the equivalent condition
$|v^*Bv|^2\le v^*K^2v$ for every real unit vector $v$, so this is
a compact constraint. For $t>0$ define
\[
 R_t=\frac1\pi\int_\R(X_s+tI)^{-1}\,ds,\qquad L_t=R_t^{-1},
 \qquad L_tZ_t+Z_tL_t=-i[B,L_t].
\]
Here $[B,L]=BL-LB$ and $i^2=-1$. Positivity of $L_t$ makes the
Sylvester equation uniquely solvable with $Z_t$ Hermitian.
In Appendix~\ref{app:action} we prove
\begin{equation}\label{eq:pencil}
 K^2-B^2+tI=L_t^2+Z_t^2+i[B,Z_t].
\end{equation}
Let $\nu=\sigma-1/2$. Fix $c_\sigma>0$ by
\[
 c_\sigma\int_0^\infty t^\nu
   \left(t^{-1/2}-(t+u)^{-1/2}\right)\,dt=u^\sigma\qquad(u\ge0).
\]
The integral at one converges precisely for $0<\sigma<1$, and
scaling gives the formula. For real columns $A,D_1$ let
$H_t=(tI+(AA^*)^r)^{1/2}$ and set
\begin{equation}\label{eq:defect}
\begin{aligned}
 \defect_K(A,D_1)=\min_{B:\,X_s\ge0}\bigg\{&|D_1-BA|^2\\
 {}+c_\sigma\int_0^\infty t^\nu\Big(&\|L_t^{-1/2}Z_t\|_{\HS}^2
      +q\|L_t^{-1/2}(L_t-H_t)\|_{\HS}^2\Big)\,dt\bigg\}.
\end{aligned}
\end{equation}
The minimum is understood in $[0,\infty]$. At fixed $t>0$ the
integrand is continuous, by domination of the resolvent at infinity
and invertibility in the Sylvester equation. Fatou's lemma and
compactness give attainment and lower semicontinuity. Replacing
$s,B$ by $\ell s,\ell B$ and $t$ by $\ell^2t$ scales $L,Z,H$ by
$\ell$. Since $2\nu+3=2p$,
\begin{equation}\label{eq:scaling}
 \defect_{\ell K}(\ell^\sigma A,\ell^{\sigma+1}D_1)
      =\ell^{2p}\defect_K(A,D_1).
\end{equation}

\begin{lemma}[Action with both squares]\label{lem:action}
There is a real lower triangular matrix $C_0$ such that for $A=C_0U$,
$z=|A|^2$,
\begin{equation}\label{eq:action}
 \int_{\R}\big(Y(W,z)+\defect_K(A,A')\big)\dd+\mix
 \le DM-b\sum_i k_i^\alpha,\qquad
 \mix=\sum_{l\le i}(k_l^2-k_i^2)|(C_0)_{il}|^2 .
\end{equation}
\end{lemma}

We record the provenance of this argument. The following sources use
the same finite-dimensional action method.
\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\smallskip
\begin{tabular}{@{}p{.23\linewidth}p{.71\linewidth}@{}}
\hline
Source & Input to the argument\\
\hline
\cite[Thms.\ 1.1, 2.1]{O1} & Scalar constant and finite-interval action.\\
\cite[Secs.\ 2--6]{O2} & Matrix inequality, regularized field and
sign-equivariant connecting path.\\
\cite[Thms.\ 1.1, 3.1]{O3} & Equality classification, triangular loss
and integrated squares in (3.11), (5.7), (5.9) and Appendices A--B.\\
\hline
\end{tabular}
\smallskip
\end{center}
\smallskip
The estimates in \cite{O3} allow arbitrarily many rows at fixed
largest momentum. Here we retain the full integral
\eqref{eq:defect} through the path limits, before estimating
commutators. Appendix~\ref{app:action} gives the proof, including a
derivation of the pencil identities by two invariant graphs.
The subsequent estimates are uniform also in the largest momentum.

By exhaustion \eqref{eq:action} gives $S(W)\le L_* M$. The normalized
orbital $u_{a,y}(x)=\sqrt a\,u(a(x-y))$ has logarithmic derivative
$-a\tanh(ra(x-y))$, so its eigenvalue for $Q_{a,y}$ is $-a^2$.
Substitution of the hyperbolic tangent gives
\begin{equation}\label{eq:well}
 \int Q_{a,y}^p\dd=q^p b a^\alpha/r=a^\alpha/L_*,
 \qquad Dq^p=r .
\end{equation}
This proves sharpness and excludes further negative levels for a
single well.

\section{A local spectral estimate and the choice of intervals}
\label{sec:weight}

For $M>0$ define $\ell(x)>0$ by
\begin{equation}\label{eq:ell}
 \int_{x-\ell(x)}^{x+\ell(x)} W^p=\ell(x)^{-\alpha}.
\end{equation}
The left side is continuous and nondecreasing in the radius, with
limits zero and $M$. The right side decreases strictly from infinity
to zero. Inclusion gives $|\ell(x)-\ell(y)|\le|x-y|$, and
$\ell\ge M^{-1/\alpha}$. Tile the line by cells $I_j$ with centers
$x_j$ and radii $\ell_j/8$, $\ell_j=\ell(x_j)$. Starting with zero
as an endpoint, solve successively for the centers on both sides.
The functions $x\mapsto x\pm\ell(x)/8$ are increasing onto $\R$ and
cell lengths are bounded below.

Put $w_j=\ell_j^{-\alpha}$. Then
\begin{equation}\label{eq:cells}
 \int_{I_j}W^p\le w_j,\qquad \sum_jw_j\le CM.
\end{equation}
Indeed, for a finite collection, consider the intervals of radii
$\ell_j$ in order of increasing radii, keeping each one disjoint
from those already kept. Assign each rejected interval to a kept
interval $k$ that it meets. In a class
$2^d\ell_k\le\ell_j<2^{d+1}\ell_k$ there are only $O(1)$ such
assignments to $k$, by disjointness of the original cells. Sum the
geometric weights $2^{-d\alpha}$ and use \eqref{eq:ell} for the kept
intervals. Taking the supremum over finite collections proves the claim.

\begin{lemma}[Weighted negative spectral multiplier]\label{lem:mult}
For $f\in L^2(\R)$ one has
\begin{equation}\label{eq:mult}
 \|\ell (H_W)_-^{1/2}f\|_2\le C\|f\|_2 .
\end{equation}
\end{lemma}
\begin{proof}
On $I_j$, H\"older gives $\int W\le C/\ell_j$, and
$\ell\asymp\ell_j$. Using
\[
 \sup_I|f|^2\le |I|^{-1}\int_I |f|^2+
              2\|f\|_{2,I}\|f'\|_{2,I}
\]
and absorbing the derivative term after multiplication by $C/\ell_j$
gives
\[
 \int W|f|^2\le\tfrac12\|f'\|_2^2+C\int\ell^{-2}|f|^2 .
\]
In a spectral band $s\le k<\sqrt2s$ take a unit vector $f$ and write
$H_W f=-(3/2)s^2f+g$, where $g$ belongs to the band and
$\|g\|_2\le s^2/2$. Let $l=\min(\ell,L)$ and let $A_s$ be the norm of
multiplication by $l^2$ from the band to $L^2$. The form $h_W$ gives
\[
 \operatorname{Re}\langle l^4 f,H_W f\rangle
 =h_W[l^2 f]-\int|(l^2)'|^2|f|^2\ge-C\|lf\|_2^2 .
\]
Here $l\le\ell$ and $|l'|\le1$. Since $\|lf\|_2^2\le A_s$ and
$|\langle l^2 f,l^2 g\rangle|\le s^2A_s^2/2$, this implies
\[
 \tfrac32s^2\|l^2 f\|_2^2\le C A_s+\tfrac12s^2 A_s^2.
\]
Take the supremum and then $L\to\infty$. We obtain
$\|\ell^2 f\|_2\le Cs^{-2}\|f\|_2$ on this band.

Partition both the momenta and the values of $\ell$ geometrically
with ratio $\sqrt2$, using left endpoints $s$ and $d$, respectively.
The block of $\ell(H_W)_-^{1/2}$ from $s$ to $d$ has norm at most
$C\min(ds,(ds)^{-1})$. Indeed the spectral factor preserves the band
and costs at most $\sqrt2s$, and on the output band one can use
either $\ell\le\sqrt2d$ or $\ell\le\ell^2/d$. The bounds have
summable rows and columns uniformly, so Cauchy--Schwarz proves
\eqref{eq:mult} on finite sums. Closedness of multiplication by
$\ell$ gives the general case.
\end{proof}

The column in Lemma~\ref{lem:action} satisfies
\begin{equation}\label{eq:row}
 A''=K^2A-WA+E,\qquad E=(C_0K^2-K^2C_0)U .
\end{equation}
Apply \eqref{eq:mult} to each combination with coefficients
$(C_0)_{il}(k_l^2-k_i^2)/k_l$, $l\le i$. Triangularity gives
$(k_l^2-k_i^2)^2/k_l^2\le k_l^2-k_i^2$. Hence
\begin{align}
 \int\ell^2|E|^2&\le C\mix,\qquad
 e=Y(W,z)+\defect_K(A,A')+\ell^2|E|^2,\nonumber\\
 \int e&\le C\left(DM-b\sum_i k_i^\alpha\right).
 \label{eq:e}
\end{align}
In particular there is no factor $k_1$ in the control of row mixing.

\subsection{Discarding cells}
Assume $\delta\le h^N$ with $N$ as in Theorem~\ref{thm:A}. Take
enough levels that $DM-b\sum_i k_i^\alpha\le2Dh^NM$. This finite list
is fixed for the construction. Put
\[
 H=h^{-1},\qquad \mathcal B=H^{10000q},\qquad
 B_j^*=[x_j-4H\ell_j,x_j+4H\ell_j].
\]
Discard a cell if some $x\in B_j^*$ has $\ell(x)<h^4\ell_j$. Assign
it to the cell $k$ containing such an $x$. Then $\ell_k\le2h^4\ell_j$.
For fixed $k$ and a dyadic range of $\ell_j$, disjointness allows
$O(H)$ candidates. Summing their weights starting at
$\ell_k/(2h^4)$ gives at most $Ch^{4\alpha-1}M$ in all by
\eqref{eq:cells}.

The remaining $B_j^*$ have overlap at most $Ch^{-2}$. Indeed at
$x\in B_j^*$ one has $h^4\ell_j\le\ell(x)\le(1+4H)\ell_j$, hence
$O(1+\log H)$ dyadic classes with $O(H)$ cells each.
Now discard those with $\int_{B_j^*} e>h^{N/2}w_j$. By \eqref{eq:e}
this costs at most $Ch^{N/2-2}M$ in weight. Keep a finite subset of
the remaining cells, losing at most $h^2 M$ more by \eqref{eq:cells}.
Since $\alpha>1$, the total omitted cost is $o(h)M$.

On a retained cell use $\xi=(x-x_j)/\ell_j$ and substitute
\[
 (W,A,K,E,\ell)\longmapsto
 (\ell_j^2W,\ell_j^\sigma A,\ell_j K,\ell_j^{\sigma+2}E,\ell/\ell_j),
\]
evaluating functions at $x_j+\ell_j\xi$. In these coordinates put
$B_d=[-dH,dH]$. The equations \eqref{eq:ell} and \eqref{eq:row}
keep their form and
\begin{equation}\label{eq:local}
 \int_{B_4}W^p\le CH^{17},\qquad
 \int_{B_4}(Y+\defect_K+|E|^2)\le CH^{8-N/2}\le\mathcal B^{-4000}.
\end{equation}
For the first bound cover $B_4$ by $O(H^5)$ intervals of radius
$h^4$ centered in it. The rescaled $\ell$ is at least $h^4$, so each
costs at most $H^{4\alpha}$ by \eqref{eq:ell}. For the second bound
the integral of $e$ scales by $\ell_j^\alpha=1/w_j$ by
\eqref{eq:scaling}, and removing the weight from $|E|^2$ costs at
most $H^8$. All subsequent smallness requirements on $h$ depend
only on $\gamma$.

\section{From the row equation to solitary wells}\label{sec:phase}

We work in the rescaled coordinate, now called $x$. On $B_4$ set
\[
 z=|A|^2,\qquad m=A^*A',\qquad g=|A'|^2,\qquad w=|KA|^2 .
\]
The letter $m$ in this section denotes a scalar function. The local
bounds below hold simultaneously on all retained cells. We include
the powers to make the choice of $N$ reproducible. Appendix~\ref{app:power}
collects the numerical comparisons.

\subsection{Discarding high rows in an integral}
By \eqref{eq:young} and \eqref{eq:local},
$\int_{B_4}(z^q+z+W)\le CH^{17}$ and
$\|W-qz^r\|_{p,B_4}\le\mathcal B^{-900}$. Testing
\eqref{eq:row} against $\zeta^2 A$ and absorbing the term with
$\zeta\zeta'$ gives
\begin{equation}\label{eq:test}
 \int\zeta^2(g+w)\le C\int
   \left((|\zeta'|^2+\zeta^2W)z+\zeta^2|E||A|\right)
\end{equation}
for smooth cutoffs supported in $B_4$. We use uniformly bounded
derivatives between nested intervals. Since $1/p+1/q=1$,
H\"older bounds the potential term. The identities
\begin{equation}\label{eq:mprime}
 z'=2m,\qquad m'=g+w-Wz+A^*E
\end{equation}
then bound the $L^1$ norms of $z',m'$ on $B_3$. Using
$\int|m|\le\|A\|_2\|A'\|_2$ there, we have
\begin{equation}\label{eq:rough}
 \int_{B_3}(g+w)+\sup_{B_3}(z+|m|)\le H^{20}.
\end{equation}

For $J\ge1$ let $P_J=\ind_{\{K\le J\}}$ and $A_>=(I-P_J)A$. Then
\begin{align}
 \int_{B_2}(|A_>'|^2+|KA_>|^2)&\le \mathcal B^5/J+\mathcal B^{-1900},
 \label{eq:hi}\\
 \sup_{B_2}|P_JA'|&\le \mathcal B^5(1+J^2). \label{eq:lo}
\end{align}
Indeed $\int_{B_3}|A_>|^2\le J^{-2}\int_{B_3}w$. Applying the interval
supremum estimate to the norm of the column gives
$\sup_{B_3}|A_>|^2\le\mathcal B^2/J$. Now apply \eqref{eq:test} to the
projected equation with a cutoff from $B_3$ to $B_2$. For the low
rows integrate $(P_J A)''=K^2P_JA-WP_JA+P_JE$ from a point with
derivative no larger than its root mean square on $B_2$.
These arguments use only norms of columns.

\begin{lemma}[Projected angular estimate]\label{lem:angle}
Let $T_0=2000q$ and $\Omega=B_2\cap\{z^r\ge h^{T_0}\}$. Then
\begin{equation}\label{eq:angle}
 \int_{B_2}|w-g-z^{r+1}|\le\mathcal B^{-140},\qquad
 \int_\Omega (g-m^2/z)\le\mathcal B^{-140}.
\end{equation}
\end{lemma}
\begin{proof}
Set $J=\mathcal B^{300}$ and $d^2=\defect_K(A,A')$.
The set in $B_2$ where $d>1$ has measure at most $\mathcal B^{-4000}$.
On it the integral of $g+w+z^q$ is at most $\mathcal B^{-290}$ by
\eqref{eq:hi}, \eqref{eq:lo}, \eqref{eq:rough} and $|KP_JA|\le J|A|$.

At a remaining point choose a minimizer in \eqref{eq:defect} and
average over $1\le t\le2$ to find $L=L_t$, $Z=Z_t$, $H_t$ with
\[
 |A'-BA|\le d,\qquad
 \|Z\|+\|L-H_t\|\le C\sqrt{\|L\|}\,d .
\]
Matrix norms without a subscript are operator norms. Since
$\|H_t\|\le\mathcal B$ and $d\le1$, the last inequality bounds
$\|L\|$ by $\mathcal B^2$. The Sylvester equation now gives
\begin{equation}\label{eq:com}
 \|Z\|+\|L-H_t\|+\|[B,L]\|\le\mathcal B^6 d .
\end{equation}
In \eqref{eq:pencil} take the quadratic form on $A$.
The commutator costs at most $2|BA|\|Z\||A|$.
Replacing $BA$ by $A'$ and $L^2$ by $H_t^2=tI+(AA^*)^r$ yields
\[
 |w-g-z^{r+1}|\le\mathcal B^{15}d(1+|A'|).
\]
This proves the first assertion by Cauchy--Schwarz.

To control a commutator with $H_t-L$ we first restrict its output.
On unit vectors $v=P_Jv$, \eqref{eq:pencil} gives
$|Bv|^2\le J^2+t+2|Bv|\|Z\|$. Thus
$\|P_J B\|=\|B P_J\|\le C(J+1+\|Z\|)$.
In $P_J[B,H_t-L]A$ this controls the first product, and the second
uses $|BA|\le|A'|+d$. With \eqref{eq:com} we obtain
\[
 |P_J[B,H_t]A|\le\mathcal B^{16}(1+J)d(1+|A'|).
\]
For $z>0$ put $P_A=AA^*/z$. The rank-one structure gives exactly
\[
 [B,H_t]A=(\sqrt{t+z^r}-\sqrt t)(I-P_A)BA.
\]
On $\Omega$ the inverse scalar factor is at most
$(\sqrt{t+z^r}+\sqrt t)h^{-T_0}\le\mathcal B^2$. Therefore
\[
 |P_J(I-P_A)A'|\le\mathcal B^{20}(1+J)d(1+|A'|).
\]
The right side has integral at most $\mathcal B^{-1600}$.
In $\langle A',(I-P_A)A'\rangle$ pair this projected vector with
$P_J A'$ using \eqref{eq:lo}. The complementary pairing costs at most
$\|A_>'\|_{2,B_2}\|A'\|_{2,B_2}\le\mathcal B^{-145}$.
Adding the omitted set proves the second assertion. No commutation
between $P_A$ and $P_J$ has been used. The choices of $B,t$ served
only to bound measurable scalar quantities pointwise.
\end{proof}

\subsection{The scalar phase}
For a point $|x_0|\le1/8$ with $z(x_0)^r\ge h$ we construct one
candidate well. Work on the component of $\{z^r>h^{T_0}\}$ in $B_2$
containing $x_0$. Put $v=m/z$ and $F_0=v^2+z^r$ there. From
\eqref{eq:mprime} we get $z'=2vz$ and
\begin{equation}\label{eq:e1}
 v'=-rz^r+e_1,\qquad
 e_1=\frac{2(g-m^2/z)+(w-g-z^{r+1})+A^*E}{z}-(W-qz^r).
\end{equation}
Since $z^{-1}\le H^{T_0/r}\le\mathcal B^2$, Lemma~\ref{lem:angle}
gives $\|e_1\|_1\le\mathcal B^{-130}$. For
$\omega=\artanh(v/\sqrt{F_0})$ differentiation gives
\begin{equation}\label{eq:phase}
 F_0'=2ve_1,\qquad \omega'=-r\sqrt{F_0}+e_1/\sqrt{F_0},
 \qquad z^r=F_0\sech^2\omega .
\end{equation}
Indeed $(z^r)'=2rvz^r$ and the numerator
$F_0v'-vF_0'/2$ in the derivative of $\omega$ equals
$(F_0-v^2)(-rF_0+e_1)$. The cancellation avoids division by
a small $z^r$ in the phase error.

Let $a=\sqrt{F_0(x_0)}$, $y=x_0+\omega(x_0)/(ra)$ and
$\Lambda=100\log H$. By \eqref{eq:rough} and the stronger threshold
at $x_0$ one has $\sqrt h\le a\le H^{30q}$ and
$\cosh\omega(x_0)=a/z(x_0)^{r/2}\le H^{31q}$.
Since $q/r=p<2$, $|\omega(x_0)|\le r\Lambda$. Hence
\[
 x_0\in J_{a,y}(\Lambda),\qquad J_{a,y}(5\Lambda)\subset B_2,
\]
using $H^{1/2}\log H=o(H)$. On the component $|v|\le\mathcal B^3$,
$1/\sqrt{F_0}\le\mathcal B^2$. Integrating \eqref{eq:phase} first
for $F_0$ and then for $\omega$, using
$|\sqrt{F_0}-a|\le|F_0-a^2|/a$, gives
\[
 |F_0-a^2|\le\mathcal B^{-125},\qquad
 |\omega+ra(x-y)|\le\mathcal B^{-120}.
\]
On the overlap with $J_{a,y}(5\Lambda)$ it follows that
$z^r\ge c h^{1+1000r}$, since $\sech^2 t\ge e^{-2|t|}$.
As $T_0>2+1000r$, continuity prevents exit from the component on
either side of $x_0$ within that interval. The bounded derivative of
$\sech^2$, the bound $a^2\le\mathcal B$ and \eqref{eq:young} now imply
\begin{equation}\label{eq:candidate}
 \int_{J_{a,y}(5\Lambda)} |W-Q_{a,y}|^p\le\mathcal B^{-100}.
\end{equation}

\subsection{Selection and restoration of units}
Returning to physical coordinates gives scale $\lambda=a/\ell_j$
and center $x_j+\ell_j y$. The error in \eqref{eq:candidate} becomes
at most $\mathcal B^{-100}w_j\le\mathcal B^{-100}H^{\alpha/2}
\lambda^\alpha$. In each retained cell, the part with rescaled
$z^r<h$ costs at most $C(h^p+\mathcal B^{-900p})w_j$, by its fixed
rescaled length and the estimate of $W-qz^r$. The sum is $o(h)M$.

Every other point of a retained cell belongs to its candidate interval
of radius $\Lambda$ in well coordinates. These intervals lie in a
bounded set and have a positive lower length bound for the given
problem, since only finitely many cells were kept. Choose one of length
at least half the remaining supremum, delete all that meet it, and
repeat. Disjointness forces termination in finitely many steps. Each
deleted interval has length at most twice that of the interval that
removed it, so the fivefold enlargements cover all the candidate points.

On each selected interval, comparison on its unit core gives
$\int W^p\ge c\lambda^\alpha$, by \eqref{eq:candidate} and
\eqref{eq:well}. Thus $\sum\lambda^\alpha\le CM$. On their union
the summed error is $o(h)M$. Outside that union the mass on the
fivefold enlargements is bounded by
\[
 C\left(e^{-2rp\Lambda}+\mathcal B^{-100}H^{\alpha/2}\right)
     \sum\lambda^\alpha
\]
by integration of the model tails. This upper bound requires no
overlap estimate on the enlargements. Cutting the selected wells
further to $R=\log H$ costs at most $C h^{2rp}M$ in $p$-th power.
Together with the omitted cells this proves
$\int|W-F|^p=o(h)M$, hence \eqref{eq:forward} for sufficiently small
$h$.

\section{Spectral comparison and kinetic energy}\label{sec:kinetic}

\subsection{Cancellation of the first variation}
Fix an $R$-train, abbreviate $J_j=J_{a_j,y_j}(R)$, $u_j=u_{a_j,y_j}$
and let $v_j=v_{a_j,y_j,R}$ be given by \eqref{eq:cutoff}. On a
unit well, $u,u',u''=O(e^{-|x|})$. Differentiation, rescaling and
normalization give
\begin{align}
 \|(H_F+a_j^2)v_j\|_2&\le C a_j^2 e^{-R},&
 \|v_j\|_{2q}^2&\le C a_j^{1/p},\nonumber\\
 \||v_j|^2-|u_j|^2\|_q&\le C a_j^{1/p}e^{-2R},&
 \langle v_j,(H_F+a_j^2)v_j\rangle&\le C a_j^2e^{-2R}.
 \label{eq:tests}
\end{align}
In fact the ground-state equation gives
\[
 \langle v_j,(H_F+a_j^2)v_j\rangle
 =a_j^2\int |\chi_R'|^2 u^2\dd\,/\,\|\chi_R u\|_2^2 .
\]
Put $e=W-F$, $d=M^{-1}\int|e|^p$, $d_j=\int_{J_j}|e|^p$ and
$x_j=d_j/a_j^\alpha$. We may take $d\le1$, as the converse is trivial
otherwise. By the triangle inequality and the fixed unit-core mass,
\begin{equation}\label{eq:weights}
 \sum_j a_j^\alpha\le CM,\qquad
 \left|\sum_j a_j^\alpha-L_* M\right|
   \le CM(d^{1/p}+e^{-2rpR}).
\end{equation}
Indeed the omitted fraction in \eqref{eq:well} is $O(e^{-2rpR})$.

The form compression of $H_W$ is diagonal on the $v_j$ by disjointness.
Write $t_j=a_j^{-2}\int_{J_j}e|v_j|^2$. Then $|t_j|\le Cx_j^{1/p}$,
since $(1+\alpha)/p=2$. Min--max gives
\[
 S(W)\ge\sum_j a_j^\alpha(1+t_j-Ce^{-2R})_+^\gamma .
\]
This holds also for concave spectral moments. For real $t$,
$(1+t)_+^\gamma\ge1+\gamma t-C|t|^p$, by Taylor expansion at zero
and $1<p<2$ away from zero. Using \eqref{eq:tests} to replace $v_j$
by $u_j$ in the linear term costs at most
$Ce^{-2R}\sum a_j^\alpha(1+x_j)$. Thus
\begin{equation}\label{eq:linear}
 S(W)\ge\sum_j a_j^\alpha+
 \sum_j\gamma a_j^{\alpha-2}\int_{J_j}e|u_j|^2-CM(e^{-2R}+d).
\end{equation}
Normalization gives
\[
 \gamma a_j^{\alpha-2}|u_j|^2=L_*p Q_{a_j,y_j}^{p-1}.
\]
Indeed $\| \sech^\sigma(r\,\cdot)\|_2^2=\mathrm B(1/2,\sigma)/r$
and $b=\sigma\mathrm B(1/2,\sigma)/\gamma$.
The derivative of $x^p$ is $(p-1)$-H\"older on $[0,\infty)$, so
$W^p\le F^p+pF^{p-1}e+C|e|^p$, including where $F=0$.
Integration and $L_*\int F^p\le\sum a_j^\alpha$ show that the linear
terms cancel in $L_*M-S(W)$. Taking the infimum proves
\eqref{eq:back}. The two sharpness examples are given in
Sections~\ref{sec:obstructions} and \ref{sec:residue}.

For \eqref{eq:lists} sort the numbers
\[
 t_j^*=a_j^\alpha(1-Ce^{-2R}-Cx_j^{1/p})_+^\gamma
\]
and append zeros. Both sorted lists in \eqref{eq:lists} dominate
this list coordinatewise, by min--max and $t_j^*\le a_j^\alpha$.
Since $1-(1-u)_+^\gamma\le\max(1,\gamma)u$ for $u\ge0$,
H\"older and \eqref{eq:weights} give
$\sum t_j^*\ge L_*M-CM(e^{-2R}+d^{1/p})$.
The sum of absolute differences is at most
$S(W)+\sum a_j^\alpha-2\sum t_j^*$. Take $d\le h$ and $e^{-R}=h$
to obtain \eqref{eq:lists}.

\subsection{Proof of Theorem~\ref{thm:D}}
Write $\Gamma=\sum_l n_l|f_l\rangle\langle f_l|$ in an orthonormal
basis, with $0\le n_l\le1$. Then
$\rho_\Gamma=\sum_l n_l|f_l|^2$ and
$\mathcal K=\sum_l n_l\|f_l'\|_2^2$, omitting zero occupations.
The density is integrable and
$\|\rho_\Gamma\|_\infty\le2(\Tr\Gamma)^{1/2}\mathcal K^{1/2}$.
At $\gamma=1$ the spectral theorem gives
\begin{equation}\label{eq:dual}
 \int W\rho_\Gamma-\mathcal K\le S(W)\le L_*\int W^{3/2},
 \qquad L_*=\frac4{3\sqrt3\pi}.
\end{equation}
All traces with $H_W$ below are form traces. For
$W=3K_0\rho_\Gamma^2$, $L_* M=2K_0\int\rho_\Gamma^3$.
This gives $\varepsilon\ge0$ and
\[
 (2-3\varepsilon)\mathcal K\le S(W)\le2(1-\varepsilon)\mathcal K,
 \qquad \delta\le\frac{\varepsilon}{2(1-\varepsilon)}.
\]
For small positive $\eta\ge\varepsilon$ use \eqref{eq:forward}
with $h=\eta^{1/N}$. Then $M\asymp\mathcal K$ and
$\sum a_j^2=2\mathcal K+O(h^{2/3}\mathcal K)$ by \eqref{eq:weights}.
H\"older bounds $\int (W-F)\rho_\Gamma$ in absolute value by
$Ch^{2/3}\mathcal K$, so
\begin{equation}\label{eq:slack}
 0\le S(F)+\Tr(H_F\Gamma)
 \le L_*\int F^{3/2}+\mathcal K-\int F\rho_\Gamma
 \le Ch^{2/3}\mathcal K.
\end{equation}

Let $P=P_F$, $P^\perp=I-P$ and
$s_j=1-\langle v_j,\Gamma v_j\rangle$. The competitor
$\Gamma_1=P+P^\perp\Gamma P^\perp$ is a trace-class contraction
with finite kinetic energy since $P$ has a finite smooth basis.
In the two diagonal blocks of $\Tr H_F(\Gamma-\Gamma_1)$ the only
contribution is $\sum_j (a_j^2+O(a_j^2e^{-2R}))s_j$.
The off-diagonal terms in absolute value total at most
$2\sum_j\|P^\perp H_F v_j\|_2$, since $\|\Gamma v_j\|\le1$.
Hence \eqref{eq:tests}, \eqref{eq:dual} and \eqref{eq:slack} give
\[
 \sum_j a_j^2s_j-Ch\sum_j a_j^2
 \le \Tr(H_F\Gamma)-\Tr(H_F\Gamma_1)\le Ch^{2/3}\mathcal K.
\]
No trace norm of the state multiplies the cutoff error.

Direct integration using $u'=-u\tanh(2x)$ gives
$\|u'\|_2^2=1/2$ and $\int u^6=2/\pi^2$. Thus
$\|\partial_x P\|_{\HS}^2=\frac12\sum a_j^2+O(h\sum a_j^2)
=\mathcal K+O(h^{2/3}\mathcal K)$.
By functional calculus $\|(I-\sqrt\Gamma)v_j\|^2\le s_j$.
In the Hilbert--Schmidt inner product take a basis starting with the
$v_j$ and integrate by parts. The difference between
$\langle\partial_x P,\partial_x\sqrt\Gamma\rangle_{\HS}$ and
$\|\partial_x P\|_{\HS}^2$ has absolute value at most
\[
 \sum_j\|v_j''\|_2\sqrt{s_j}
 \le C\Big(\sum a_j^2\Big)^{1/2}\Big(\sum a_j^2s_j\Big)^{1/2}
 \le Ch^{1/3}\mathcal K .
\]
Expansion of the square proves \eqref{eq:kinetic}.

Conversely $B=\sqrt\Gamma-P$ satisfies $-I\le B\le I$, and $B^2$
is trace class with kinetic energy $\|\partial_x B\|_{\HS}^2$ by
spectral decomposition. Taking the norm of each row of the two
Hilbert--Schmidt kernels gives
$|\sqrt{\rho_\Gamma}-\sqrt{\rho_P}|\le\sqrt{\rho_{B^2}}$ almost
everywhere. The kinetic inequality just proved gives
\[
 \|\sqrt{\rho_\Gamma}-\sqrt{\rho_P}\|_6
 \le(\|\partial_x B\|_{\HS}^2/K_0)^{1/6}=o(\mathcal K^{1/6}).
\]
Also $\|\partial_x P\|_{\HS}^2/\mathcal K\to1$.
For \eqref{eq:cutoff} the normalized cutoffs converge in $H^1$ and
$L^6$ in orbital coordinates. By disjointness both $\int\rho_P^3$
and $\|\partial_xP\|_{\HS}^2$ scale by the same sum $\sum a_j^2$.
The unit integrals above give
$K_0\int\rho_P^3/\|\partial_xP\|_{\HS}^2\to1$, proving the converse.

\begin{example}[A shrinking transition]\label{ex:cutoff}
On the right replace the cutoff by
$\chi((x-R+\ell)/\ell)$ with $\ell=e^{-2R}$, keeping the prescribed
left transition. Normalize the product with $u$ and let $\Gamma=P$
be its rank-one projection. The approximation error is zero.
On $[R-\ell,R]$ one has $e^R u(x)\to c_\infty$ uniformly, so the
squared derivative of the cutoff contributes
$c_\infty^2\int_0^1|\chi'|^2>0$ in the limit. The cross term tends
to zero by Cauchy--Schwarz and the vanishing derivative energy of $u$
there. The sixth power integral still tends to $2/\pi^2$.
Thus the kinetic deficit stays positive.
\end{example}

\section{Obstructions to stronger estimates}\label{sec:obstructions}

\begin{lemma}[A half-well bound]\label{lem:halfwell}
For $a>0$, $0<L\le\infty$ and $f\in H^1(0,L)$ with $f(0)=0$,
\[
 \int_0^L 2r^2a^2\sech^2(rax)|f|^2\dd\le\int_0^L|f'|^2\dd.
\]
In particular the factor $q/(2r^2)<1$ leaves a strict form margin
for $Q_{a,0}$.
\end{lemma}
\begin{proof}
The function $w=\tanh(rax)$ solves $-w''=2r^2a^2\sech^2(rax)w$.
Writing $f=wg$ and integrating leaves $\int w^2|g'|^2$ and the
outer term $(w'/w)(L)|f(L)|^2\ge0$ for finite $L$.
The inner term vanishes since $|f(x)|^2/x\le\int_0^x|f'|^2\to0$.
Letting $L$ increase proves the infinite case. The margin follows
from $2r^2>1+r$.
\end{proof}

\subsection{The power of the distance in the converse}
Take $X\downarrow0$, $R=|\log X|^2$ and add
$X^{-1}\ind_{[0,X^{1+p}]}$ to $Q_{1,0}\ind_{[-R,R]}$.
The added cost is $X(1+o(1))$ since the background is bounded,
and the added mass is $X^p$. On $f(0)=0$ the spike costs at most
$X^{1+2p}\|f'\|_2^2$ by $|f(x)|^2\le x\|f'\|_2^2$. By
Lemma~\ref{lem:halfwell} the form remains nonnegative on this
codimension-one space. The normalized ground state has bounded kinetic
energy by the uniform $L^1$ bound and the line supremum inequality.
Thus its binding energy is at most $1+O(X^p)$ by comparison with
the full well, and there are no other negative levels. Consequently
$\delta\ge cX$ although $d_R\le CX$ and $e^{-2R}$ decays faster
than every power of $X$.

\subsection{Identifying a local profile}
Suppose trains with $R\to\infty$ converge in $L^p$ on every compact
interval to a function bounded below by a positive constant on $[-1,1]$.
Some profile has value bounded below at a point in this interval.
Its scale $a$ is bounded below, and its center stays bounded since
$a^2e^{-2ra|x-y|}$ is small uniformly for such scales when $|y|$
is large. The unit subcore therefore lies in a fixed compact set.
Its cost bounds $a$ above. Pass to a convergent subsequence of
parameters. The chosen core eventually contains any fixed compact
interval, so the limit agrees almost everywhere with the corresponding
single well. In particular, for limit $Q_{1,0}$ the parameters must
converge to $(1,0)$, by its peak and center. The same argument applies
in translated and rescaled observation windows.

\subsection{Proof of Theorem~\ref{thm:B}}
For $W=(1+t)Q_{1,0}$, $t\downarrow0$, the full orbital trial and
the linear identity in Section~\ref{sec:kinetic} give
$\delta\le Ct^2$ by Taylor expansion. The deficit is positive for
$t>0$, since otherwise \eqref{eq:forward} and the preceding observation
would identify this potential with a single well, impossible by
decay and peak. If $\beta>1/2$, the absolute norm error on $[-1,1]$
would be $o(t)$. The parameters of the matched well converge to
$(1,0)$. The translation and scale derivatives there are $-Q'$ and
$2Q+xQ'$ for $Q=Q_{1,0}$. They are independent by parity, and $Q$
is outside their span since $xQ'/Q$ is nonconstant. The differential
on the parameter unit circle thus has a strictly positive minimum
norm. A first-order expansion forces parameter displacement $O(t)$.
Dividing by $t$ and passing to a subsequence then contradicts the
span condition.

For the common-radius obstruction take two scale-one wells centered
at $0,d$, each cut at $d/2$, and let $d\to\infty$. Add a third well
with $A^\alpha=e^{sd}$, $s>0$ fixed, centered at $100(s+5)d$ and
cut at radius $(s+4)d$ in its own units. Then
\begin{equation}\label{eq:pair}
 M\asymp e^{sd},\qquad 0<\delta\le C_s(1+d)e^{-(2+s)d}.
\end{equation}
Positivity again follows by local identification and compact support.
For the other bound, take the two unit orbitals cut smoothly at $3d$
using \eqref{eq:cutoff}. Their Gram matrix is
$G_2=I+O((1+d)e^{-d})$ by integrating $e^{-|x|-|x-d|}$.
Let $B_2$ be the form matrix of $H_W+1$ on them. The lost own
potential tail contributes $O(e^{-(r+1)d})$, and the orbital cutoff
costs $O(e^{-6d})$. The other well contributes at most
\[
 C\int e^{-2|x|}e^{-2r|x-d|}\dd=O(e^{-2d}),
\]
since $r>1$. Thus both diagonal entries are $O(e^{-2d})$ in absolute
value. Off the diagonal apply the orbital equation to one factor.
The cutoff residual is $O(e^{-3d})$ in $L^2$ and the product of the
two orbitals is $O(e^{-d})$ on the support of the bounded-mass
potential difference near the pair. This gives $O(e^{-d})$.
It follows that
\[
 |\tr(G_2^{-1}B_2)|\le C(1+d)e^{-2d},\qquad
 \|G_2^{-1/2}B_2G_2^{-1/2}\|\le Ce^{-d}.
\]
Taylor expansion at depth one bounds the sum of the two compressed
moments below by $2-C(1+d)e^{-2d}$. The disjoint third orbital loses
at most $CA^\alpha e^{-2(s+4)d}$ by \eqref{eq:tests}. Min--max and
$L_* M\le A^\alpha+2$ prove \eqref{eq:pair}.

Now take $s=q=rp$. If $\beta>r/(q+2)$ the allowed relative norm
error is $O(e^{-(r+\epsilon)d})$ for some $\epsilon>0$. The absolute
$p$-th power error tends to zero since $rp=q$. Local identification
matches the two unit wells with scales $1+o(1)$ and center errors
$o(1)$. They are distinct, hence $R\le(1/2+o(1))d$.
In the large well's units the matched profile has scale $b'=1+o(1)$
and center $y=o(1)$. Put $l=R/b'$. Outside its core the target
has scaled cost at most $C(e^{-2rp l}+e^{-qd})$, including both
small wells. The scaled error is $O(e^{-p(r+\epsilon)d})$, so the
same cost bound holds for all other profiles together. By their
unit-core masses and disjointness their combined height is at most
\[
 C(e^{-2rp l}+e^{-qd})^{2/\alpha}=o(e^{-2r l}).
\]
Here $2p>\alpha$, $l\to\infty$ and $l\le(1/2+o(1))d$.
On $[y+l+1,y+l+2]$ the matched core is absent, but the scaled target
is at least $c e^{-2r l}$. This contradicts the scaled norm error,
which is $O(e^{-(r+\epsilon)d})$. We have proved
$\beta\le r/(q+2)=1/(1+3\sigma)$.

Finally if $N<5$, take $h=e^{-R}$, $d=(2-\epsilon)R$ and
$A^\alpha=e^{(1-\epsilon)R}$, choosing $0<\epsilon<1$ with
$5-3\epsilon>N$. This fixes $s=(1-\epsilon)/(2-\epsilon)$.
Equation~\eqref{eq:pair} gives $\delta\le h^N$ eventually. The
required absolute error $hM=o(1)$ in $p$-th power again forces
matching both unit wells, contrary to disjointness at radius $R$.

\section{Periodic and stationary costs}\label{sec:packing}

\subsection{Thermodynamic normalization}
On a unit-period potential, Dirichlet moments for integer lengths
are superadditive by adding a Dirichlet condition at a joining point.
Zero extension of test functions compares them with the line moment
of $W_n=W\ind_{[0,n]}$, which is at most $nL_*m$. Thus $s(W)$ exists.
On a circle of $n$ cells the Dirichlet form domain has codimension
one in the periodic domain. The unit-cell supremum estimate, summed
over cells, bounds the deepest energy uniformly in $n$ for fixed $m$.
Interlacing therefore changes the moment by $O_m(1)$.
Unit translation on the circle splits the form into fibers with
twists $\theta=2\pi j/n$, $0\le j<n$. A fiber has the form on
$H^1(0,1)$ with $f(1)=e^{i\theta}f(0)$. Gauging by $e^{i\theta x}$
puts all fibers on a common domain. The form bound and min--max
give continuity of the eigenvalues and a uniform finite bound on
the number below zero by comparison with the free form. Thus
the moments are continuous even at crossings through zero, and
Riemann sums give the normalized average $\av{\cdot}_\theta$ with
measure $d\theta/(2\pi)$. For period $P$, the change
$x=P\xi$, $W\mapsto P^2W(P\xi)$ multiplies both the moment per
period and the cell cost by $P^\alpha$.

\subsection{A packing estimate}
Suppose the line deficit for $W_n$ is at most $e^{-NR}$ for a large
$R$. Apply \eqref{eq:forward} with $h=e^{-R}$. Let
$b_0=\int_{-1}^1 Q_{1,0}^p$. Retain a well if the integral of
$W_n^p$ over $J_{a_j,y_j}(1)$ is at least $c_1a_j^\alpha$,
$c_1=2^{-p}b_0$. Each rejection costs at least $c_1a_j^\alpha$ in
$p$-th power error by the reverse triangle inequality. Consequently
\begin{equation}\label{eq:retain}
 \sum_{\rm retained} a_j^\alpha\ge c_0\int W_n^p
\end{equation}
by \eqref{eq:weights}. All retained intervals meet $[0,n]$, and
at most two protrude through its endpoints.

For periodic data $a_j^\alpha\le C m(1+1/a_j)$ since a unit core
meets at most $2+2/a_j$ cells in positive length. Splitting at $a_j=1$
gives $a_j^{\alpha+1}\le C m(1+m^{1/\alpha})$. Summing lengths
$2R/a_j$ of the interior intervals yields
\[
 c_0nm\le O_m(1)+ Cnm(1+m^{1/\alpha})/R .
\]
Choosing $R=C_2(1+m^{1/\alpha})$ with $C_2$ sufficiently large
contradicts this for all large $n$. The line moment dominates the
Dirichlet moment, proving the positive lower bound in
Theorem~\ref{thm:C}.

For general cell costs in that theorem let $A^\alpha=C_1B$ with
$C_1$ large enough that $A>2$ and $2B\le c_1A^\alpha/2$.
Each retained unit core with $a_j>A$ meets at most two cells, so
at least $c_1a_j^\alpha/2$ of its cost comes from cells with $m_i>B$.
Disjointness bounds the total such weight by
$2c_1^{-1}\sum_{i<n}m_i\ind_{\{m_i>B\}}$. The other retained wells
have total weight at most $2A^\alpha+n A^{\alpha+1}/(2R)$ by lengths.
Choose $c_\gamma$ sufficiently small in the tail condition and then
$R=C_2(1+B^{1+1/\alpha}/\mu)$ with $C_2$ sufficiently large.
These upper bounds contradict \eqref{eq:retain} for large $n$, giving
\eqref{eq:tail}. For stationary $W$ apply the pointwise ergodic
theorem to $m_0$ and $m_0\ind_{\{m_0>B\}}$ for all positive integer
$B$ on a common full-measure set. The conditional tails decrease
to zero. This supplies an admissible $B$ wherever the conditional
mean $\mu$ is positive, without an ergodicity assumption.

\section{Separated boxes and one-well scattering}\label{sec:boxes}

Pass to period $T=(L_*m)^{1/\alpha}$ and
$V(x)=T^{-2}W(x/T)$. Then $L_*\int_0^T V^p=1$ and the deficit is
$1-S_{\per}$, where $S_{\per}$ is the Bloch moment per period in
these units. We first derive coarse information for competitors of
deficit at most $e^{-T}$. The trial in Section~\ref{sec:residue}
will justify this restriction independently.

\begin{lemma}[Reduction to a repeated block]\label{lem:boxes}
For large $T$ every such competitor admits a cut of the period
with $1\le n_0\le C$ centers, of scales $c\le a_i\le C$. Their cyclic
distances $d_i$ to the next center satisfy $d_i\ge cT$ and
$\sum_i d_i=T$. In coordinates centered at site $i$, let $V_i$
be $V$ restricted to $[-d_{i-1}/2,d_i/2]$ and extended by zero.
For some $c_1>0$,
\begin{equation}\label{eq:close}
 \|V_i-Q_{a_i,0}\|_1+\|V_i-Q_{a_i,0}\|_p\le Ce^{-c_1T},\qquad
 \sum_i a_i^\alpha=1+O(e^{-c_1T}).
\end{equation}
\end{lemma}
\begin{proof}
Fix $0<c_0<\min(1/4,1/(2N))$ and set $R=c_0T$. By the Dirichlet
limit, for arbitrarily large multiples $n$ of nine the zero extension
from $n$ periods has line deficit below $e^{-NR}$. Use
\eqref{eq:forward}. Averaging over disjoint nine-period blocks gives
one block with total $p$-th power error $O(e^{-R})$. Recenter it
at zero. Any train interval meeting $[-T,T]$ has radius at most
$2T$. Otherwise it contains a full period inside the block, yet its
scale is below $c_0/2$ and its total cost is less than
$(c_0/2)^\alpha/L_*$. Since no other interval contributes there,
this contradicts norm comparison with $V$.

The relevant scales are therefore at least $c_0/2$ and the centers
lie in $[-3T,3T]$. The unit core lies in the block, bounding the
scale above by the block cost. Disjointness now bounds the number
of intervals and separates the centers by at least $cT$. Choose
$x\in[-T,0]$ such that $x,x+T$ are both at distance at least $c'T$
from these centers, by excluding finitely many intervals with
sufficiently small $c'$. Across either cut the contribution of
centers on the other side is exponentially small. Repeat the centers
inside $[x,x+T]$. There is at least one by its cost, and the new
cyclic spacing is at least $2c'T$ across the cut. On this period the
original truncation tails and all changes across the cuts are
exponentially small in $L^p$. Splitting at midpoints of the repeated
centers omits and adds only exponential model tails. H\"older on
length $T$ absorbs a power of $T$ by decreasing $c_1$. This gives
both norm estimates, and \eqref{eq:well} gives the sum of weights.
\end{proof}

\begin{lemma}[Counting levels]\label{lem:levels}
Each $V_i$ has one negative eigenvalue $-k_i^2$ and every fiber has
exactly $n_0$ negative levels. For possibly smaller $c_1$,
\begin{equation}\label{eq:isolated}
 |k_i-a_i|\le Ce^{-c_1T},\qquad
 0\le\Delta_i=L_*\int V_i^p-k_i^\alpha\le Ce^{-c_1T},
 \qquad \Delta=\sum_i\Delta_i .
\end{equation}
\end{lemma}
\begin{proof}
Impose zeros at the centers. On each half-box of length $L$ the
margin of Lemma~\ref{lem:halfwell} absorbs the perturbation in
\eqref{eq:close}, since $\|f\|_\infty^2\le L\int |f'|^2$ and $L\le T$.
The isolated exterior is free. This gives the upper counts by
codimension. Disjoint cutoffs of the model orbitals inside the boxes
test at uniformly negative energies by \eqref{eq:tests} and
\eqref{eq:close}. This proves the lower counts. The kinetic norms
and suprema of the normalized isolated ground states are uniformly
bounded by the $L^1$ bound and the line supremum estimate. Comparing
Rayleigh quotients on both ground states gives the first estimate.
The line inequality and \eqref{eq:well} give the others.
\end{proof}

For later use, the scattering arguments up to the sign of the
interaction only require bounded $n_0$, compact positive scales,
$d_i\ge cT$, and the two norm estimates in \eqref{eq:close}.
The weight sum then equals $L_*\int_0^T V^p+O(e^{-c_1T})$.

\subsection{Scattering at imaginary momentum}
Let $\operatorname{Re}k>0$ and solve $-f''-V_i f=-k^2 f$.
The solution $f_+$ equal to $e^{-kx}$ beyond the right edge is
$A_i(k)e^{-kx}+B_i^l(k)e^{kx}$ beyond the left edge. Define $f_-$
by reflection, with coefficient $B_i^r$ on the right. The Wronskian
gives the same $A_i$ on both sides. The reflection amplitudes are
$R_i^{l,r}=B_i^{l,r}/A_i$ and transmission is $1/A_i$. With
$m_+=e^{kx}f_+$ variation of constants gives
\begin{align}
 m_+(x)&=1-\int_x^\infty
       \frac{1-e^{-2k(y-x)}}{2k}V_i(y)m_+(y)\,dy,\label{eq:volterra}\\
 A_i&=1-\frac1{2k}\int V_i m_+,\qquad
 B_i^l=\frac1{2k}\int e^{-2ky}V_i(y)m_+(y)\,dy .\label{eq:AB}
\end{align}
On compact subsets of the right half-plane, ordered iterates are
bounded by $C^j\|V_i\|_1^j/j!$. This proves holomorphy, uniform
boundedness of $m_+,A_i$ and Lipschitz dependence on bounded $L^1$
sets, the latter by subtracting the equations and iterating.
For $Q_{a,0}$ the formulas for $B^{l,r}$ hold in
$0<\operatorname{Re}k<ra$, and those for $m_+,A$ in the whole
right half-plane. Write $R_a$ for the common model reflection,
distinguishing it from the box reflections by the absence of a
side superscript.

\begin{lemma}[Sign and regular part]\label{lem:sign}
Zeros of $A$ in the right half-plane are simple and are precisely
the bound-state momenta. For the model,
\begin{equation}\label{eq:sign}
 R_a(k)=R_1(k/a),\qquad R_a(k)<0\quad(0<k<a),\qquad
 R_1(k)=\frac{\rho}{k-1}+\rho_0+O(k-1).
\end{equation}
\end{lemma}
\begin{proof}
The Wronskian $\mathcal W(f_-,f_+)=f_-f_+'-f_-'f_+$ equals $-2kA$.
At a zero the decaying solutions are dependent, so self-adjointness
forces $k$ real positive. Conversely a bound state gives a zero.
At such a zero the identity
$\mathcal W(f_-,\partial_k f_+)'=2k f_- f_+$, with limits
$-2kA'(k)$ on the left and zero on the right, yields
$A'(k)=\int f_- f_+\ne0$. For the model these limits follow by
\eqref{eq:volterra}--\eqref{eq:AB} and exponential tails since $ra>a$.
At $k=a$, evenness and the explicit orbital give $f_-=f_+$ and
$B^l=1$, so the residue is $a c_\infty^2$. Dilation gives the scaling.

For the sign apply $\partial_x+a\tanh(rax)$ to the scattering
solution. Factoring the second-order operators in opposite orders
changes the potential term in the Hamiltonian to the positive barrier
$(r-1)a^2\sech^2(rax)$. Its Volterra equation has a plus sign,
so $m_+\ge1$, $A>0$ and $B^l<0$. On the left the ratio of reflected
to incident coefficients has been multiplied by $(a-k)/(a+k)>0$
for $0<k<a$. This proves strict negativity.

We compute the finite part to make the coefficient in
\eqref{eq:periodic} explicit. Take $a=1$, $\lambda=\sigma k$ and
$z=(1-\tanh(rx))/2$. For $\sigma<\lambda<1$ put
\[
 C_\lambda=\frac{\Gamma(1+\lambda)}
                 {\Gamma(1+\sigma)\Gamma(\lambda-\sigma)},\qquad
 M(z)=C_\lambda\int_0^1 t^\sigma(1-t)^{\lambda-\sigma-1}
                          (1-zt)^\sigma\,dt .
\]
Then $m_+=M(z)$. Indeed substitution into the differential equation
requires
\[
 z(1-z)M''+(1+\lambda-2z)M'+\sigma(1+\sigma)M=0,\qquad M(0)=1 .
\]
Expanding the binomial and integrating by the beta formula gives
successive coefficient ratio
$(j-\sigma)(j+1+\sigma)/((j+1)(j+1+\lambda))$, which verifies the
equation and the decaying normalization. Hence
\[
 A=M(1)=\frac{\Gamma(1+\lambda)\Gamma(\lambda)}
                 {\Gamma(1+\sigma+\lambda)\Gamma(\lambda-\sigma)} .
\]
For $z=1-\epsilon$ substitute $1-t=\epsilon v$ into
$(M(z)-M(1))/\epsilon^\lambda$. Since
$1-z\sim e^{2rx}$ on the left, the limit is $B^l$. By domination
by the integrable limiting integrand it equals
\[
 C_\lambda\int_0^\infty v^{\lambda-\sigma-1}
          ((1+v)^\sigma-v^\sigma)\,dv
 = C_\lambda\frac{\sigma}{\lambda}
       \mathrm B(\lambda-\sigma,1-\lambda).
\]
For the equality write the difference as
$\sigma\int_0^1(v+t)^{\sigma-1}\,dt$ and scale $v$ by $t$.
In identifying $B^l$, the error in replacing the first integral in
\eqref{eq:AB} by its full-line value is $O(e^{2rx})=o(e^{2kx})$.
Taking the logarithmic derivative of $(k-1)B^l/A$ at $k=1$ from
above, using $z\Gamma(z)=\Gamma(1+z)$, gives
\[
 \frac{\rho_0}{\rho}=
 \sigma\big(\psi(1)+\psi(1+2\sigma)-\psi(\sigma)
                       -\psi(1-\sigma)-1/\sigma\big).
\]
This proves \eqref{eq:sign}.
\end{proof}

\subsection{The cost of remote perturbations}
The exponential weight in $B_i^l$ may magnify a small error at the
left edge. We measure that error by the isolated deficit
$\Delta_i$ before computing interactions.

\begin{lemma}[Tail estimate]\label{lem:tail}
There is a nonnegative $U_i$ with
\begin{equation}\label{eq:envelope}
 V_i(x)\le Ce^{-2rk_i|x|}+U_i(x),\qquad
 \|U_i\|_p\le C\Delta_i^{1/p}.
\end{equation}
\end{lemma}
\begin{proof}
The positive normalized isolated ground state $\phi_i$ satisfies
$\phi_i(x)\le Ce^{-k_i|x|}$. On the right use $f_+(x,k_i)$.
For large fixed $L$, \eqref{eq:close} makes the mass beyond $L$
uniformly small, so $m_+(L)\ge1/2$ by \eqref{eq:volterra}. The
supremum bound on $\phi_i$ controls the proportionality factor.
Use $f_-$ on the left. Apply Lemma~\ref{lem:action} to this single
level. For some scalar $c_i\ge0$ it gives
$\int Y(V_i,c_i^2\phi_i^2)\le b\Delta_i$. The bound
$Y\ge z^q/2-Cw^p$ gives $c_i\le C$, since the exponential bound
and normalization imply a positive lower bound on
$\int\phi_i^{2q}$ by H\"older on a fixed interval.
Where $V_i$ exceeds a sufficiently large multiple of
$(c_i^2\phi_i^2)^r$, we have $Y\ge DV_i^p/2$.
Use $U_i=V_i$ there and zero elsewhere.
\end{proof}

Pass to a subsequence with fixed $n_0$ and $a_i\to b_i>0$. Around
the distinct limiting values take disjoint small circles in the
right half-plane. All $A_i$ are bounded away from zero on their union
by \eqref{eq:close}, \eqref{eq:AB} and Lemma~\ref{lem:sign}.
For a side with adjacent spacing $d$ set $x=\operatorname{Re}k$ and
$\widetilde R_i=e^{-kd}R_i^{\rm side}$. Uniformly on these circles,
\begin{equation}\label{eq:Rbound}
 |\widetilde R_i|\le
 C\big((1+T)e^{-\min(x,rk_i)d}+\Delta^{1/p}\big).
\end{equation}
Indeed on the left half-box the weight in the scaled integral is
$e^{-x(d-2|y|)}$ for $|y|\le d/2$. Its $L^q$ norm is uniformly
bounded. Apply H\"older to $U_i$ and integrate the exponential in
\eqref{eq:envelope}. The other half needs only the unweighted mass
times $e^{-xd}$. Reflection handles the right side.

If $x\le ra_i-\eta_0$ for a fixed $\eta_0>0$, we also have
\begin{equation}\label{eq:Rreplace}
 |\widetilde R_i-e^{-kd}R_{a_i}(k)|
 \le C\big(e^{-xd-c_2T}+\Delta^{1/p}\big)
\end{equation}
for some $c_2>0$. On $|y|\le\epsilon_0 T$ use \eqref{eq:close}
and Lipschitz dependence of $m_+$, choosing $2x\epsilon_0<c_1/2$
uniformly. On the complement both model and envelope tails gain
$e^{-c_2T}$ even before scaling, by the margin and
\eqref{eq:isolated}. The exceptional part is estimated after scaling
as above. The denominators differ by $O(e^{-c_1T})$. This proves
\eqref{eq:Rreplace} within the strip where the model reflection is
defined.

\section{The Bloch trace and the optimized gap}\label{sec:residue}

\subsection{The matching determinant}
At a box endpoint use the two free waves $e^{\pm k(x-x_{\rm edge})}$
as a basis of Cauchy data. An incident wave decays in its direction
of travel. Conversion from the centered coordinates in
\eqref{eq:AB} gives the map from incident to outgoing amplitudes
\[
 S_i(k)=\begin{pmatrix}
 e^{-kd_{i-1}}R_i^l & e^{-k(d_{i-1}+d_i)/2}/A_i\\
 e^{-k(d_{i-1}+d_i)/2}/A_i & e^{-kd_i}R_i^r
 \end{pmatrix}.
\]
In fact for a wave incident from the left, divide $f_+$ by its
left incident amplitude $A_i e^{kd_{i-1}/2}$ and read off the two
outgoing coefficients. The other column follows by reflection.
Let $P_\theta$ carry outgoing amplitudes to the adjacent incident
slots, including opposite factors $e^{\pm i\theta}$ at the seam of
a period. Put $U_\theta=P_\theta\diag_i S_i$.

\begin{lemma}[Trace formula]\label{lem:matching}
Up to a nowhere-zero analytic factor the fiber determinant is
\begin{equation}\label{eq:matching}
 \left(\prod_i A_i(k)\right)\det(I-U_\theta(k)).
\end{equation}
For $\Phi(k)=k^\alpha$ with its real branch on the positive axis,
the positively oriented circles $\mathcal C$ above give
\begin{equation}\label{eq:log}
 S_{\per}-\sum_i k_i^\alpha
 =\sum_{\mathcal C}\frac{1}{2\pi i}\int_{\mathcal C}
    \Phi'(k)\sum_{l\ge1}\frac{\av{\tr U_\theta^l}_\theta}{l}\,dk .
\end{equation}
\end{lemma}
\begin{proof}
Starting from two initial data per box, let $I_i,O_i$ be the matrices
of its incident and outgoing coefficients. Both are analytic for
$\operatorname{Re}k>0$, since the fundamental solution is analytic
by ordered iteration and the free basis is invertible.
The matching matrix is $I_{\rm in}-P_\theta O_{\rm out}$ with the
two block diagonal matrices of coefficients. In the free basis at
the right endpoint one incident coordinate is the right incident
coefficient itself. The left incident coefficient of the right
decaying solution is $A_i$ times a nonzero exponential. The change
from initial data has nonvanishing determinant by Wronskian
conservation. Thus $\det I_i$ equals $A_i$ times a nonzero analytic
factor. Factor on the right by $I_{\rm in}$ wherever invertible.
This proves \eqref{eq:matching} and its continuation through every
individual pole.

On the circles, \eqref{eq:isolated}, \eqref{eq:Rbound} and the
spacing give $\|U_\theta\|\le Ce^{-\lambda T}$ for some $\lambda>0$,
uniformly in the twist. The trace series for $\log\det(I-U_\theta)$
therefore converges absolutely on the contours and gives zero winding.
The argument principle counts $n_0$ zeros in the disks in total.
To check multiplicities, every zero has positive real $k$ by
self-adjointness and has order at least the kernel dimension, by
expansion in a basis beginning with the kernel. The $n_0$ negative
fiber levels of Lemma~\ref{lem:levels} have momenta bounded away from
zero by the trials and bounded above by the interval supremum
estimate with uniformly bounded period mass $\int_0^T V$.
On the compact real range outside the disks, the same small-entry
estimate and nonvanishing of the $A_i$ exclude zeros. Thus the
orders equal the physical multiplicities. Applying the weighted
argument principle to the ratio in \eqref{eq:matching}, integrating
by parts and averaging over $\theta$ proves \eqref{eq:log}. The minus
sign from the logarithmic series cancels that from integration by parts.
\end{proof}

\subsection{Closed walks on the line}
Put
\[
 D_*=\min_i\{d_i\min(a_i,a_{i+1})\},\qquad X=e^{-D_*}+\sqrt\Delta.
\]
We have $D_*\ge cT$. The following error estimate keeps the full
dependence on $\Delta$, which may exceed the tunneling term.

\begin{lemma}[Zero winding]\label{lem:walks}
Along the chosen subsequence, for some $c>0$,
\begin{equation}\label{eq:expansion}
 S_{\per}=\sum_i k_i^\alpha+\sum_i J_i+
      O\left(e^{-cT}\big(e^{-2D_*}+\Delta\big)\right).
\end{equation}
Here $J_i$ is the sum of residues of
\[
 \Phi'(k)e^{-2kd_i}R_{a_i}(k)R_{a_{i+1}}(k)
\]
at the smaller pole only if the two limiting scales differ, and
at the cluster of both poles if their limits agree. A coincident pair
is evaluated as a double pole.
\end{lemma}
\begin{proof}
First choose disjoint neighborhoods of the limiting scales.
For each edge the smaller limiting scale is strictly below $r$ times
either endpoint scale in the limit. On a neighborhood of the higher
limit of an unequal pair, both $x=\operatorname{Re}k$ and $rk_{\rm small}$
exceed the smaller limiting scale by a fixed margin. Preserve these
inequalities by choosing the neighborhoods small. The entry decay
$\lambda$, the gain $c_2$ in \eqref{eq:Rreplace} on the lower or
common neighborhood, and the gains from strict margins times
$d_i/T$ can now be bounded below independently of further shrinking.
Constants in front may depend on the final circles. Since $p<2$,
\eqref{eq:isolated} gives
$\Delta^{1/p}\le Ce^{-c_3T}\sqrt\Delta$ for some $c_3>0$.
Choose $\eta$ smaller than one tenth of all these positive exponents,
and shrink the circles so $|x-a_i|<\eta$ on the circle about $b_i$
for all large $T$.

Expand the trace into products of scattering events followed by
crossings. The twist integral annihilates paths of nonzero winding,
so the remaining walks close on the lifted line, with starting slot
in one period. On a given circle call a site marked if its limiting
scale is the center of that circle. A walk missing marked sites has
zero contour integral by holomorphy. An event at a marked site costs
at most
\[
 Y_T=C(1+T)e^{\eta T}X .
\]
This follows from \eqref{eq:Rbound} for reflection and
$a_i d_{i-1},a_i d_i\ge D_*$ for transmission. On an edge adjacent
to a marked site, the neighbor's reflection back across that edge
also costs at most $Y_T$, since $xd\ge D_*-\eta T$ and
$rk_jd\ge D_*-o(1)$ at the neighbor.

If there are at least two visits to marked sites, the product contains
two such small factors. If there is only one visit, the walk must
reflect there, since deleting that vertex disconnects the lifted
line. An immediate reflection at the neighbor closes a walk of length
two or causes another visit to the marked vertex. Otherwise the
neighbor transmits both on departure and on return. The two
transmission factors together cost at most $Ce^{-xd}e^{-xd'}$
where $d'$ is the next spacing. This supplies a second factor
$Ce^{\eta T}X$ and an additional exponential gain. The argument
also covers one and two boxes per period because the vertices are
on the line.

Each unused event costs at most $Ce^{-\lambda T}$, decreasing
$\lambda$ initially to cover the extra spacing gain if necessary.
There are at most $2n_0\,2^l$ walks of length $l$. Thus for $l\ge3$
the first case is bounded by $2n_0\,2^l Y_T^2(Ce^{-\lambda T})^{l-2}$,
and in the single-visit case by
$C2n_0\,2^l Y_T^2e^{-\lambda T}(Ce^{-\lambda T})^{l-3}$.
The geometric sums are $O(e^{-cT}X^2)$ after the contour integrations.
There is no length-one walk of winding zero.

In length two the two orientations of a reflection pair cancel
$1/2$ in the logarithm, leaving
$\sum_i e^{-2kd_i}R_i^r R_{i+1}^l$.
On the lower circle of an unequal pair, or on the common circle,
each scaled factor is bounded by $Y_T$. By \eqref{eq:Rreplace}
its replacement error is at most
$Ce^{-(\min(c_2,c_3)-\eta)T}X$. On the larger circle of an unequal
pair the reflection at the smaller site gains an exponential over $X$
by \eqref{eq:Rbound}, since
$\min(x,rk_{\rm small})d\ge D_*+c'T$ there. The other factor is at
most $Y_T$. Thus this circle can be omitted at the stated precision,
without continuing a model reflection beyond its strip. Other circles
give zero. The residue theorem and $X^2\le2(e^{-2D_*}+\Delta)$
prove \eqref{eq:expansion}.
\end{proof}

\subsection{Merging poles and exclusion of multiple centers}
For different limiting scales, \eqref{eq:sign} and the positive
residue imply $J_i\le-c e^{-2d_i\min(a_i,a_{i+1})}$.
For equal limits write $a\le b'$ for the two scales and set
\[
 H(k)=\Phi'(k)(k-a)R_a(k)(k-b')R_{b'}(k).
\]
By \eqref{eq:sign} and scaling, $H$ is uniformly positive and $H'$
uniformly bounded on the real segment between the poles as they
merge. The sum of residues is the divided difference
\begin{equation}\label{eq:divdiff}
 J_i=\frac{e^{-2b'd_i}H(b')-e^{-2ad_i}H(a)}{b'-a},
\end{equation}
with the derivative interpretation at equality.
Since $2d_i H-H'\ge c d_i$ there, integration gives
\[
 -J_i\ge c e^{-2ad_i}
    \frac{1-e^{-2(b'-a)d_i}}{b'-a}\ge c' e^{-2ad_i}.
\]
The quotient at equality is $2d_i$. Separate simple-pole bounds
would lose uniformity in this limit. From \eqref{eq:expansion} we get
\begin{equation}\label{eq:exclusion}
 L_*\int_0^T V^p-S_{\per}\ge c(\Delta+e^{-2D_*}).
\end{equation}
Under the normalization of Lemma~\ref{lem:boxes}, if $n_0\ge2$
then $\min d_i\le T/2$ and $\max a_i\le1+O(e^{-c_1T})$. The deficit
is at least $c'e^{-T}$ along this subsequence.

\subsection{The one-box coefficient and optimization}
For one box $d_1=T$ and $a_1=1+O(e^{-c_1T})$.
At $a_1=1$ the double-pole residue is
\[
 e^{-2T}\big((\Phi''(1)-2T\Phi'(1))\rho^2+
                2\Phi'(1)\rho\rho_0\big).
\]
At $a_1$ use residue $a_1\rho$ and regular part $\rho_0$, and
evaluate $\Phi',\Phi''$ and the exponential at $a_1$.
The difference is $O((1+T)^2e^{-(2+c_1)T})$. Thus
\begin{equation}\label{eq:onebox}
\begin{aligned}
 1-S_{\per}
  &=\Delta+\alpha\big(2T\rho^2-(\alpha-1)\rho^2-2\rho\rho_0\big)e^{-2T}\\
  &\quad+O(e^{-cT}\Delta+e^{-(2+c)T}).
\end{aligned}
\end{equation}
The one-box constants are uniform because the separation and
closeness constants are fixed and the only limiting scale is one.

For a trial periodize $Q_{1,0}$ restricted to $[-T/2,T/2]$,
multiplying by $1+O(e^{-qT})$ to restore the cost. The norm hypotheses
of Lemma~\ref{lem:levels} hold directly. Its isolated Rayleigh trial
with the full $u$ loses at most
$C\int_{|x|>T/2}Q_{1,0}u^2=O(e^{-qT})$, hence
$0\le\Delta\le Ce^{-qT}$. Since $q>2$, \eqref{eq:onebox} gives the
upper estimate in \eqref{eq:periodic}.

Take competitors within $e^{-3T}$ of the infimum. They eventually
have deficit at most $e^{-T}$, so Lemma~\ref{lem:boxes} applies.
Any subsequence with at least two centers would have a further
subsequence with fixed count and convergent scales. The lower bound
$c'e^{-T}$ just proved contradicts the trial. Hence \eqref{eq:onebox}
applies and the coefficient of $\Delta$ is positive for large $T$.
This proves \eqref{eq:periodic} after decreasing $c$ if necessary,
without assuming an optimizer. The same argument shows that every
family with deficit $O(Te^{-2T})$ is exponentially close in $L^p$,
in these units and up to translation, to one cut unit well per period.

\subsection{Sharpness of the exponential in \eqref{eq:back}}
Fix $0<t<1$ and alternate scales $1,t$ at successive distances
$d=(1+1/t)R$, cutting each at radius $R$ in its own units.
This is a periodic sequence of touching cores, of period $2d$.
The midpoint boxes satisfy the two norm bounds of \eqref{eq:close}
with period $2d$, since tails transferred across a midpoint are
exponentially small. Their weighted period cost $C_R$ tends to
$1+t^\alpha$. The unnormalized bound \eqref{eq:exclusion} gives
\[
 C_R-S_{\per}\ge c_t e^{-2td}=c_t e^{-2(1+t)R}.
\]
Cut $n$ periods at touching endpoints. Their line moment differs
from the Dirichlet moment by $O_t(1)$, by imposing the two endpoint
zeros, using interlacing, the free exterior and bounded depth.
For each $R$ sufficiently large we can take $n$ large enough to
obtain a finite exact train with deficit at least
$c_t' e^{-2(1+t)R}$ and $d_R=0$. Taking the fixed ratio $t$ as small
as desired rules out every uniform exponential power greater than two.
This completes the proofs of Theorems~\ref{thm:A} and~\ref{thm:C},
subject only to the action lemma proved below.

\section{The critical half-moment}\label{sec:endpoint}

Here $p=\alpha=1$, $\gamma=1/2$ and $L_*=1/2$.
Weidl \cite{Weidl} proved endpoint finiteness. Hundertmark, Lieb
and Thomas \cite[Theorem 5]{HLT} proved the sharp inequality for
positive finite measures, with equality for nonzero measures only
at a single atom. We retain a loss in their Cauchy averaging argument
and relate it to the width of the first Bloch band.

\subsection{A positive-kernel loss}
Let $\mu$ be a finite compactly supported positive measure on the
line or a positive periodic measure of period one. In the periodic
case choose a cut without an atom and work in $L^2(\mu)$ on one
cell. Write $M_0$ for the mass on the line or the cell mass $m$,
respectively. For $s>0$ the two kernels are
\[
 K_s(x,y)=e^{-s|x-y|},\qquad
 K_s(\theta;x,y)=\sum_{n\in\Z} e^{-s|x-y-n|}e^{in\theta}.
\]
Use brackets for the normalized twist average, or the identity on
the line. The kernels are positive trace-class operators. Indeed the
line kernel has Fourier probability density
$p_s(\xi)=s/(\pi(s^2+\xi^2))$. The fiber kernel is a sum of outer
products of $e^{i(2\pi j+\theta)x}$ with summable nonnegative
weights $2s/(s^2+(2\pi j+\theta)^2)$ by Fourier expansion.
In particular $\av{\tr K_s}=M_0$.

Let $P_s=\ind_{\{K_s>2sI\}}$ and $N(s)=\av{\rank P_s}$.
The embedding into $L^2(\mu)$ from the form space with squared
norm $\|f'\|^2+s^2\|f\|^2$ is compact by the interval supremum and
H\"older continuity estimates. Its product with its adjoint on the
target equals $K_s/(2s)$ by the free resolvent formula, with the
given twist on a cell. Min--max shows that $\rank P_s$ counts
eigenvalues strictly below $-s^2$ for the form
$\|f'\|^2-\int|f|^2\,d\mu$. Equality at threshold corresponds to
eigenvalue $2s$ of $K_s$. Consequently the half-moment on the line
or per period is $S=\int_0^\infty N(s)\,ds$. The circle and
Dirichlet comparison of Section~\ref{sec:packing} applies to
measures by the same supremum bound.

Write $D_s=K_s-2sI$, $F(s)=\av{\tr(D_s)_+}$ and $U_t f=e^{itx}f$.
Fourier transformation of $p_h$ gives
\[
 K_{s+h}(\theta)=\int_{\R}p_h(t)\,U_t K_s(\theta-t)U_t^*\,dt.
\]
We suppress angles on the line. Define
\[
 L_h(s,\theta,t)=\tr(D_s(\theta-t))_+
    -\tr\big(P_{s+h}(\theta)U_tD_s(\theta-t)U_t^*\big)\ge0
\]
by the variational principle for the positive part. Evaluating
$F(s+h)$ on $P_{s+h}$ gives the identity
\[
 F(s)-F(s+h)=2hN(s+h)+
       \av{\int p_h(t)L_h(s,\theta,t)\,dt}_\theta .
\]
Here $0\le F\le M_0$ and $F=0$ for large $s$ by the kernel bounds.
Integrate over $s>0$ and divide by $h$. The left side is at most
$M_0$, and $\int_h^\infty N\to S$. Therefore
\begin{equation}\label{eq:loss}
 M_0-2S\ge\liminf_{h\downarrow0}
 \int_0^\infty\av{\int_\R
     \frac{L_h(s,\theta,t)}{\pi(h^2+t^2)}\,dt}_\theta\,ds .
\end{equation}

For periodic data write $\lambda_\phi(s)=\|K_s(\phi)\|$. Suppose
$\lambda_\theta(s)-2s$ and $\lambda_\phi(s)-2s$ have opposite
strict signs, with $\phi=\theta-t$. If the first is negative,
$P_{s+h}(\theta)=0$ for small $h$ by continuity. If positive, that
projection has rank at least one and $D_s(\phi)$ is strictly negative.
In both cases the pointwise lower limit of $L_h$ is at least
$|\lambda_\phi(s)-2s|$. Fatou and folding $t$ modulo $2\pi$ give
\begin{equation}\label{eq:opposite}
 m-2S\ge\int_0^\infty\iint_{\rm opposite}
    \frac{|\lambda_\phi(s)-2s|}{1-\cos(\theta-\phi)}
        \frac{d\theta\,d\phi}{(2\pi)^2}\,ds .
\end{equation}
Indeed the folded $p_h$ has Fourier coefficients $e^{-h|j|}$
in the probability normalization, so it equals
$\sinh h/(2\pi(\cosh h-\cos t))$. Dividing by $h$ gives the
displayed weight in the limit away from the diagonal.

\subsection{A transfer matrix for measures}
Let $D(s,g)$ denote the trace of the period transfer matrix for
$-u''-g\mu u=-s^2u$ with $g\ge0$. A mass $w$ gives the jump
$u'(+)-u'(-)=-gw u$. The determinant is one by Wronskian
conservation, and the twisted eigenvalue condition is
$D(s,g)=2\cos\theta$. For general measures the integral equation
adds to the free solution
\[
 -g\int_{[0,x)}\frac{\sinh(s(x-y))}{s}u(y)\,d\mu(y).
\]
Ordered iteration converges uniformly for bounded parameters, since
the ordered masses at order $j$ are bounded by $m^j/j!$.
The kernel vanishes on the diagonal, and differentiation gives
the stated jumps. The Wronskian has zero distributional derivative
by the product rule with the continuous solutions and their
derivatives of bounded variation.

Let $l_1,\ldots,l_j$ be the cyclic gaps of $j$ independent points
with law $\mu/m$, counting a singleton gap as one. Then
\begin{equation}\label{eq:transfer}
 e^{-s}D(s,g)=1+e^{-2s}+
 \sum_{j\ge1}\frac{(-gm/(2s))^j}{j!}
    \mathbb E\prod_{\nu=1}^j(1-e^{-2s l_\nu}).
\end{equation}
In the $(u,u')$ coordinates each ordered insertion is
$-g e_2 e_1^\top$ between free propagation matrices. In the trace,
cyclic contraction produces the product of the $12$ entries
$\sinh(s l_\nu)/s$. Symmetrizing the ordered integral gives $1/j!$,
with repeated points contributing zero for $j\ge2$. Multiplying by
$e^{-s}$ and using $\sum l_\nu=1$ proves \eqref{eq:transfer}.
This also shows continuity across collisions. The series allows
termwise differentiation on compact positive $s$-intervals.

Let $\kappa_0$ be the periodic ground momentum at $g=1$.
The constant trial and the maximum of the periodic kernel give
\begin{equation}\label{eq:kappa}
 \sqrt m\le\kappa_0\le(m/2)\coth(\kappa_0/2),\qquad
 D(s,1)>2\quad(s>\kappa_0).
\end{equation}
Indeed the maximum is $\coth(s/2)$ by the geometric sum and
$2\kappa_0$ is the top kernel eigenvalue at $\kappa_0$. The trace
inequality follows from absence of a larger periodic momentum and
the large-$s$ behavior of \eqref{eq:transfer}. A twisted ground
momentum is at most $\kappa_0$ by $|(|u|)'|\le|u'|$.
In particular $\kappa_0\le m/2+o(1)$ as $m\to\infty$.

\subsection{Strictness and the scale of a near optimizer}
For fixed $m$ choose $0<\theta_0<\min(\pi/2,\sqrt m)$.
The plane wave of this twist gives a negative trial, so the largest
root $s_*$ of $D(s,1)=2\cos\theta_0$ satisfies
$\sqrt{m-\theta_0^2}\le s_*\le\kappa_0$.
Above it $D(s,1)>2\cos\theta_0$ by continuity and the large-$s$
asymptote. On a short interval immediately to its right we also have
$D(s,1)<2\cos(\theta_0/2)$ by a fixed margin. The derivative bound
from \eqref{eq:transfer} makes this length uniform for $m$ in any
compact positive range, choosing $\theta_0$ from the lower endpoint.
For $\theta$ in a closed subinterval of $(\theta_0,\pi)$ there can
be no eigenvalue at momentum at least $s$, so $\lambda_\theta(s)<2s$.
For $|\phi|\le\theta_0/2$ there is a $g\in(0,1)$ with
$D(s,g)=2\cos\phi$ since $D(s,0)=2\cosh s$. A uniform bound on
$|\partial_gD|$ gives $1-g\ge c>0$, hence
$\lambda_\phi(s)-2s\ge 2s(1/g-1)\ge c'>0$.
This region in \eqref{eq:opposite} proves a uniform gap on that range.

For $0<m\le1$ use $\theta_0=\sqrt m/2$,
$2\theta_0\le\theta\le3\theta_0$, $|\phi|\le\theta_0/2$.
Then $s_*\asymp\sqrt m$ by \eqref{eq:kappa} and
$\coth(x/2)\le1+2/x$. For $s$ comparable with $\sqrt m$ and
$0\le g\le1$, $|\partial_s D|\le Cs$ and $|\partial_gD|\le Cm$.
Indeed before exponential normalization each factor
$\sinh(sl)/s$ is bounded and has derivative $O(s)$, and the
series has coefficients $(-gm)^j/j!$. The angular trace margin
is comparable with $m$, so length $c\sqrt m$ preserves a margin
$cm$ and gives $1-g\ge c$. The product of angular lengths is
comparable with $m$, while $1-\cos(\theta-\phi)\le Cm$.
Equation~\eqref{eq:opposite} gives $m-2S\ge cm$.

For large $m$ use $\theta_0=\pi/2$, so
$s_*\ge\sqrt{m-\pi^2/4}$. On $[s_*,s_*+1]$, both derivatives of
$D$ in $s,g$ are bounded by $e^{\kappa_0+C\sqrt m}$ for
$0\le g\le1$, using $m/s=O(\sqrt m)$ and
$|\partial_s(1-e^{-2sl})|\le C/s$ in \eqref{eq:transfer}.
The same angular argument works on length
$c e^{-\kappa_0-C\sqrt m}$ and yields $1-g$ at least this large.
Absorbing polynomial factors gives
\begin{equation}\label{eq:coarse}
 1-2S/m\ge e^{-2\kappa_0-C'\sqrt m}.
\end{equation}
Thus a deficit $O(m e^{-m})$ forces $\kappa_0/(m/2)\to1$.

\subsection{The comb and the sharp lower bound}
Put $a=m/2$. For a single atom per cell the form is nonnegative
on functions vanishing at the atom. For large $m$ each twist has
exactly one negative level by the plane wave trial with
$|\theta|\le\pi$. Equation~\eqref{eq:transfer} becomes
\[
 k-a+(k+a)e^{-2k}=2k e^{-k}\cos\theta .
\]
Writing $z=e^{-a}$, $c=\cos\theta$, one obtains uniformly
\begin{equation}\label{eq:comb}
 k=a+2ac z+\big(4a(1-a)c^2-2a\big)z^2+O(a^3z^3).
\end{equation}
Indeed the root lies between $a\pm4az$ by opposite signs, the
derivative of the difference is $1+O(az)$ there, and substituting
the displayed polynomial leaves $O(a^3z^3)$. Averaging gives
$S=a-2a^2e^{-2a}+O(a^3e^{-3a})$. This proves
$G_{1/2}(m)\le(1+o(1))m e^{-m}$ for measures.

Periodic convolution of any measure of fixed mass by nonnegative
mollifiers preserves mass. The forms converge uniformly on $H^1$
unit balls, also in the twist, by
$|f(x)-f(y)|\le |x-y|^{1/2}\|f'\|_2$ on adjoining cells and the
supremum estimate. The uniform lower form bound controls the
$H^1$ norms on negative spectral subspaces, whose dimensions are
uniformly bounded by free comparison. Thus min--max passes each
fiber moment, and then its average, to the limit. This proves
equality of the two infima at each $m$.

Consider now any sequence with $1-2S/m=O(m e^{-m})$.
By \eqref{eq:coarse}, $\kappa_0/a\to1$. Two independent points of
law $\mu/m$ have circular distance $d$ with $\kappa_0d\to0$ in
probability. Indeed the squared Hilbert--Schmidt norm of
$K_{\kappa_0}(0)$ divided by $m^2$ equals
\[
 \mathbb E\left(\frac{e^{-\kappa_0d}+e^{-\kappa_0(1-d)}}
                          {1-e^{-\kappa_0}}\right)^2 .
\]
It dominates $(\kappa_0/a)^2$. The integrand is at most $1+o(1)$
and is bounded away from one when $\kappa_0d\ge\epsilon>0$, proving
the assertion.

Write $H(s,g)=e^{-s}D(s,g)$. Uniformly for $|s-\kappa_0|\le1$ and
$0\le g\le2$, \eqref{eq:transfer} implies
\begin{equation}\label{eq:deriv}
 \partial_g H=-a/s+o(1),\qquad s\partial_s H=ga/s+o(1).
\end{equation}
For fixed $j\ge2$ the shortest cyclic gap is at most the circular
distance of the first two points. Thus some $s l_\nu$ tends to
zero in probability. The product in \eqref{eq:transfer} tends to
zero, as does its derivative under $s\partial_s$. When the shortest
factor is differentiated use $2s l_\nu e^{-2s l_\nu}\to0$, and
otherwise retain that short factor. Boundedness gives convergence in
expectation, uniformly on the indicated interval. Summable majorants
$C^j(1+j)/j!$ control both series. The singleton term is
$-ga(1-e^{-2s})/s$, which proves \eqref{eq:deriv}.

For $\kappa_0-6ae^{-\kappa_0}\le s\le\kappa_0$ integrate
\eqref{eq:deriv} from $H(\kappa_0,1)=2e^{-\kappa_0}$.
Then $D(s,1)=O(1)$ and
$\partial_sD(s,1)=(1+o(1))e^{\kappa_0}/a$. Hence $u=D(s,1)$
traverses $[-2,2]$ once on a subinterval, with
$ds=(1+o(1))a e^{-\kappa_0}\,du$.
There the equation $D(s,g_\phi)=2\cos\phi$ has a root near one
for every $\phi$. By \eqref{eq:deriv} the trace is strictly decreasing
in $g$ on $[0,2]$, with derivative $-(1+o(1))e^{\kappa_0}$ in
this window. Thus the mean value theorem gives
\[
 1-g_\phi=(1+o(1))(2\cos\phi-u)e^{-\kappa_0}.
\]
The error is multiplicative, with equality at a zero of both sides.
This is the smallest positive coupling that produces a level at
$-s^2$, so $\lambda_\phi(s)=2s/g_\phi$. In particular
\[
 \lambda_\phi(s)-2s=(1+o(1))\,2a e^{-\kappa_0}(2\cos\phi-u)
\]
with the indicated sign. Restrict \eqref{eq:opposite} to this
window. For each angle pair the integral of $|2\cos\phi-u|$
between $2\cos\theta$ and $2\cos\phi$ is half their squared
difference. It follows that
\begin{align*}
 m-2S&\ge(1-o(1))a^2e^{-2\kappa_0}
   \iint\frac{(2\cos\theta-2\cos\phi)^2}{1-\cos(\theta-\phi)}
                     \frac{d\theta\,d\phi}{(2\pi)^2}\\
 &= (4-o(1))a^2 e^{-2\kappa_0}.
\end{align*}
Off the diagonal the quotient is $8\sin^2((\theta+\phi)/2)$,
whose average at fixed difference is four. By \eqref{eq:kappa},
$\kappa_0\le a+o(1)$. Dividing by $m$ and using \eqref{eq:comb}
for the upper bound proves \eqref{eq:half} by taking competitors
within $o(m e^{-m})$ of the infimum.

\subsection{Stationary functions at the half-moment}
Let $W$ be integer stationary with finite positive expected cell
mass. Work on a common set of Birkhoff convergence for $m_i$,
their positive rational threshold indicators and
$\int_i^{i+1}W\ind_{\{W>B\}}$ at every integer $B\ge1$.
On a component with positive conditional mean, some $b>0$ is
exceeded by $m_i$ on a positive limiting fraction of cells, by
conditional monotone convergence. Take an integer $L$ such that
$2/L<b/2$. Among these cells in $[0,n]$ discard boundary cells and
greedily retain a positive fraction separated by at least $2L+2$.
A tent equal to one on a retained cell and decreasing linearly
to zero over distance $L$ on either side has kinetic cost $2/L$
and squared norm $1+2L/3$. Disjointness and min--max give a fixed
$0<s_1<s_2$ with
$\rank P_{s+h}\ge c n$ throughout $[s_1,s_2]$ for small positive
$h$ and large $n$, for the line measure $\mu_n=W\ind_{[0,n]}\,dx$.

Average the loss in \eqref{eq:loss} uniformly over $[-T_0,T_0]$
in $t$. In $L^2(\mu_n)$ write
$K_s=\int |e^{i\xi x}\rangle\langle e^{i\xi x}|p_s(\xi)\,d\xi$.
Split each exponential into the parts $W\le B$ and $W>B$.
The outer product of their sum is bounded above by twice the sum
of the outer products. For each $\xi$, Plancherel bounds the average
of the modulated low part by $(\pi B/T_0)I$, since
$\int_0^n |fW\ind_{\{W\le B\}}|^2\le B\|f\|_{L^2(\mu_n)}^2$.
The high part has trace $\int_0^n W\ind_{\{W>B\}}$. Dropping the
first nonnegative trace in $L_h$ therefore gives
\[
 \frac1{2T_0}\int_{-T_0}^{T_0}L_h(s,t)\,dt
 \ge(2s-2\pi B/T_0)\rank P_{s+h}
                  -2\int_0^n W\ind_{\{W>B\}} .
\]
Choose $B$ large by convergence of the conditional tails, then $T_0$
large. The right side is at least $c'n$. Since $L_h\ge0$, on this
interval we can use the positive lower bound for
$1/(\pi(h^2+t^2))$ independent of $n,h$ for $h<1$. Integration in
$s$ in \eqref{eq:loss} gives a linear loss, and Dirichlet comparison
proves strictness after division by the total mass. The Plancherel
step uses absolute continuity of the measure.

\section{Endpoint obstructions and open questions}\label{sec:open}

\subsection{Concentration at the lower endpoint}
For fixed $m>0$ set $W_\epsilon=(m/\epsilon)\ind_{[0,\epsilon]}$
on the line. The normalized exponential $\sqrt a\,e^{-a|x|}$,
$a=m/2$, has Rayleigh quotient tending to $a^2-ma=-m^2/4$.
The sharp half-moment bound gives $S(W_\epsilon)\to m/2$.
The limiting atom is outside $L^1$. In total variation norm the
distance from $W_\epsilon\,dx$ to any positive atomic train $\nu$
is exactly $m+\nu(\R)$ by mutual singularity.

\subsection{Reflectionless potentials at the upper endpoint}
At $\gamma=3/2$ we have $p=2$ and $L_*=3/16$
\cite{LT,FLW}. For completeness, the line bound follows by
removing one ground state at a time. For a real smooth compactly
supported potential $V$ with lowest eigenvalue $-a^2$, take a
positive ground state $u$ and put $F=u'/u$. Positivity follows by
minimizing with $|u|$ and using uniqueness of the initial value
problem at any zero. Then $F'+F^2=a^2-V$ and $F$ equals $a$ on
the far left and $-a$ on the far right. For $D=\partial_x-F$,
\[
 D^*D=H_V+a^2,\qquad DD^*=H_{V+2F'}+a^2 .
\]
The two products have the same positive eigenvalues by applying
$D$ and $D^*$. Only the first has a zero mode, since $1/u$ is
not square integrable. The new potential remains smooth and
compactly supported, and
\[
 \int\big(V^2-(V+2F')^2\big)\dd
   =-4\int F'(a^2-F^2)\dd=\frac{16}3 a^3 .
\]
Iteration bounds every finite partial moment by $(3/16)\int V^2$.
Approximation in $L^2$ and min--max on finite spectral subspaces
extend this to the line. The Dirichlet comparison of
Section~\ref{sec:packing} extends the bound to periodic data.
For a positive constant $V$ the moment per unit length is
\[
 \frac1{2\pi}\int_{-\sqrt V}^{\sqrt V}(V-\xi^2)^{3/2}\,d\xi
     =\frac3{16}V^2 .
\]
Constants of arbitrary positive cost therefore disprove stationary
strictness and give $G_{3/2}(m)=0$. Nonconstant periodic examples are
the Lam\'e potentials of \cite[Theorem 2.1]{Periodic}, in our sign
convention $W(x)=1+k^2-2k^2\operatorname{sn}^2(x\mid k)$ for
elliptic modulus $0<k<1$.

On the line take $W=6\sech^2x$. Differentiating $\sech^2 x$ and
$\sech x\tanh x$ gives eigenvalues $-4,-1$, with
$4^{3/2}+1=9=(3/16)\int W^2$. There can be no further negative
level. The reflectionless character also follows by applying
$-\partial_x+\tanh x$ and then $-\partial_x+2\tanh x$ to a plane
wave. Indeed for $D_j=\partial_x+j\tanh x$,
$D_j^*D_j-j^2=-\partial_x^2-j(j+1)\sech^2x$ and
$D_jD_j^*-j^2=-\partial_x^2-j(j-1)\sech^2x$.
The transformed wave has only the original traveling direction at
both infinities. If separated trains approached this potential in
$L^2$ with radii tending to infinity, the local identification in
Section~\ref{sec:obstructions} would give equality everywhere with
$2a^2\sech^2(a(x-y))$. Decay forces $a=1$ and the peak would be two.
This proves the remaining assertions of Theorem~\ref{thm:E}.

\subsection{Open questions}
The optimal forward exponent in \eqref{eq:forward} is open. In
particular we do not know whether $N=5$ suffices, or whether the
norm exponent in Theorem~\ref{thm:B} is attainable. A formulation
with individual radii could behave differently. At $1/2$ the
unrestricted-rank problem in a suitable weak metric remains open.
At $3/2$ the corresponding question is stability relative to
interacting reflectionless potentials, uniformly as the number of
levels grows. For a fixed rank the approach to the soliton manifold
is covered by \cite[Theorem 5]{FGL}.

\appendix
\section{The finite action and its limits}\label{app:action}

We prove Lemma~\ref{lem:action}. We follow the field and path
construction in \cite{O1,O2,O3}, keeping both integrated squares at
fixed matrix size until the full-line limit has been taken.

\subsection{Two graphs for the companion pencil}
For Hermitian $B,V$ suppose $X_s=(sI-B)^2+V\ge0$ on the real line.
Fix $t>0$ and write $R,L,Z$ for the matrices defined as in
Section~\ref{sec:action}. Consider
\[
 \mathcal C=\begin{pmatrix}0&I\\-B^2-V-tI&2B\end{pmatrix},\qquad
 \mathcal J=\begin{pmatrix}-2B&I\\I&0\end{pmatrix}.
\]
A block determinant gives the characteristic polynomial
$\det(X_s+tI)$. It is real on the real axis and has no real roots.
Thus the generalized eigenspaces for the two open half-planes each
have dimension equal to the block size. Each is totally isotropic
for $\mathcal J$. In fact $\mathcal J\mathcal C=\diag(-B^2-V-tI,I)$
is Hermitian. For a basis matrix $U_0$ of either space with
$\mathcal C U_0=U_0D_0$ this implies
\[
 D_0^*(U_0^*\mathcal J U_0)=(U_0^*\mathcal J U_0)D_0.
\]
The spectra of $D_0^*$ and $D_0$ are disjoint, so the intertwiner
vanishes, also for Jordan blocks. If $(0,v)$ belongs to this space,
its pairing with its image under $\mathcal C$ gives $|v|^2=0$.
Projection onto the first coordinate is therefore bijective.

Write the graph maps as $D_\pm=B\pm iS_\pm$. Isotropy gives
$D_\pm+D_\pm^*=2B$, so $S_\pm$ are Hermitian. Invariance gives
$D_\pm^*D_\pm=B^2+V+tI$. Hence
\[
 X_s+tI=(sI-D_\pm^*)(sI-D_\pm),\qquad
 (sI-D_\pm)^{-1}=(X_s+tI)^{-1}(sI-D_\pm^*).
\]
Subtracting the two resolvents puts $i(S_++S_-)$ on the right
of $(X_s+tI)^{-1}$. Their symmetric real-line integrals are
$\pm i\pi I$ by integration on Jordan blocks, since higher poles
integrate to zero. Thus $R(S_++S_-)=2I$ and $L=(S_++S_-)/2$.
Adding and subtracting the two constant coefficients with
$Z=(S_+-S_-)/2$ gives
\begin{equation}\label{eq:graph}
 V+tI=L^2+Z^2+i[B,Z],\qquad LZ+ZL=-i[B,L].
\end{equation}
Uniqueness in the second equation identifies $Z$. Taking
$V=K^2-B^2$ proves \eqref{eq:pencil}. In an $L$-eigenbasis the
diagonal of $Z$ vanishes. Multiplying the second equation on both
sides by $R$ gives $i[R,B]=-(RZ+ZR)$. Consequently the commutator
in the first contributes $-2\tr(RZ^2)$ after multiplication by
$R$ and tracing, and
\begin{equation}\label{eq:trace}
 \tr(R(V+tI))=\tr L-\tr(RZ^2).
\end{equation}

\subsection{Recovering the integrated squares}
Assume for now $X_s\ge dI$ uniformly for some $d>0$.
Put $P=t^{-1/2}I-R$ and $N_0=c_\sigma\int_0^\infty t^\nu P\,dt$.
For small $t$, $R=O(1)$. For large $t$, comparison by the
resolvent identity with $(sI-B)^2$ gives $P=O(t^{-3/2})$ by
integration of $C(s^2+t)^{-2}$. In particular $N_0$ exists.
Define
\begin{align*}
 f(t)&=\frac{\tr V}{\sqrt t}
 -\frac1\pi\int_{\R}\log\frac{\det(X_s+tI)}{\det((sI-B)^2+tI)}\,ds,\\
 g_0(t)&=\tr(L-2\sqrt t I+tR).
\end{align*}
The logarithm is $O(|s|^{-2})$ at infinity. Factoring with $D_+$,
the sum of the positive imaginary parts of the upper roots is
$\tr S_+=\tr L$. For $a,b>0$ the integral of
$\log((s^2+a^2)/(s^2+b^2))$ is $2\pi(a-b)$ by differentiation.
Real shifts of a single logarithm change its symmetric cutoff
integral by $o(1)$, as the two boundary increments cancel to
order $O(1/R_{\rm cut})$. Applying the scalar formula with
multiplicity and then tracing \eqref{eq:graph} yields
\[
 f=\tr V/\sqrt t-2\tr(L-\sqrt t I)
   =t^{-1/2}\tr\big((L-\sqrt t I)^2+Z^2\big).
\]
By \eqref{eq:trace} and differentiation under the integral,
\[
 \tr(PV)=f+g_0+\tr(RZ^2),\qquad tf'=-f/2-g_0 .
\]
Indeed $f'=-\tr V/(2t^{3/2})+\tr P$, with domination from the
resolvent identity locally in $t$. All terms of the first sum
are nonnegative, including $g_0$ by scalar diagonalization.
Thus $t^{\nu+1}f\to0$ at both ends by the bounds on $P$.
Integration by parts gives $\int t^\nu g_0=\sigma\int t^\nu f$.

For $D_2\ge0$ let $H=(tI+D_2)^{1/2}$ and
$f_0=\tr(D_2/\sqrt t-2(H-\sqrt t I))$.
Integrating the scalar normalization of $c_\sigma$ in each eigenvalue
from zero gives $c_\sigma\int t^\nu f_0=\tr(D_2^p)/p$. By cyclicity,
\[
 \|L^{-1/2}(L-H)\|_{\HS}^2=g_0-\tr(PD_2)+f_0.
\]
In particular $\tr(HRH)=\tr(R(tI+D_2))$ without a commutation
hypothesis. If $N_0\ge0$, set $D_2=N_0^r$.
Using $q\sigma=1+\sigma$, $rp=q$ and $q(1-1/p)=1$ gives
\begin{equation}\label{eq:integral}
\begin{aligned}
 \tr(N_0V)-\tr(N_0^q)
  =c_\sigma\int_0^\infty t^\nu\Big(&\|L^{-1/2}Z\|_{\HS}^2\\
          &+q\|L^{-1/2}(L-(tI+N_0^r)^{1/2})\|_{\HS}^2\Big)\,dt .
\end{aligned}
\end{equation}
This is the integrated identity used in \cite[Appendix A]{O3}.

\subsection{The regularized field}
Fix the finite diagonal $K>0$ and put $\kappa=\max_i k_i$. For
$\tau>0$ define on $y\ge0$
\[
 f_\tau(y)=\frac{c_\sigma}{\pi}\int_0^\infty t^\nu
      ((t+\tau)^{-1}-(t+\tau+y)^{-1})\,dt
\]
and continue by the tangent at zero for $y<0$.
The derivative on the positive axis is a positive multiple of
$(y+\tau)^{\nu-1}$ by scaling. Thus $f_\tau$ is increasing, concave
and $C^1$. On real symmetric matrices define
\[
 M_\tau(B)=\lim_{R_0\to\infty}\int_{-R_0}^{R_0}
      \big(f_\tau(s^2 I-2sB+K^2)-f_\tau(s^2)I\big)\,ds .
\]
This field is locally Lipschitz. Indeed for large $|s|$ subtract the
odd term $-2s f_\tau'(s^2)B$. The remainder and its Lipschitz
constant on bounded $B$-sets are $O(|s|^{2\nu-2})$.
For the value use Taylor's formula on $|y-s^2|\le C|s|$,
including the linear $f_\tau'(s^2)K^2$. For differences the derivative
of the scalar remainder is $O(|s|^{2\nu-3})$, and the matrix
argument costs $2|s|$. A scalar Lipschitz estimate transfers to
Hilbert--Schmidt norm by taking entries between eigenbases of the two
arguments. Since $2\nu-2<-1$ the symmetric limit is locally uniform.

There is a primitive $J_\tau$ satisfying
$dJ_\tau(B)[H]=-\tr(M_\tau(B)H)$. In fact let $F_\tau'=f_\tau$.
For $s\ne0$ the negative integrand is the gradient of
\[
 \frac{\tr F_\tau(s^2I-2sB+K^2)}{2s}+f_\tau(s^2)\tr B
\]
by trace differentiation, justified by $C^1$ polynomial
approximation. At zero the integrand is constant in $B$.
Integrate the gradients along closed paths, then in $s$ on symmetric
finite intervals, and pass to the locally uniform limit. All closed
path integrals vanish, giving the primitive without integrating
the singular scalar expression at zero.

Let
$\mu_\tau(z)=\int_\R(f_\tau(s^2+z)-f_\tau(s^2))\,ds$.
This function is strictly increasing, vanishes at zero and equals
$(z+\tau)^\sigma-\tau^\sigma$ for $z\ge0$ by the scalar resolvent
integral. Translating $s$ by a fixed amount in the first term
does not affect the symmetric integral, since the derivative at
infinity is $O(|s|^{2\nu-1})=o(1)$ and the function is even.
Scalar Jensen in the spectral measure of a unit vector $v$ gives
after completing the square in $s$
\begin{equation}\label{eq:jensen}
 v^*M_\tau(B)v\le\mu_\tau(v^*K^2v-(v^*Bv)^2).
\end{equation}
If $Be_i=y e_i$ on a coordinate, then
$M_\tau(B)e_i=\mu_\tau(k_i^2-y^2)e_i$.
Conjugation by diagonal signs preserves the field equivariantly.
On a diagonal path we have
\begin{equation}\label{eq:boundary}
 J_\tau(-K)-J_\tau(K)
   =\sum_i\int_{-k_i}^{k_i}\mu_\tau(k_i^2-y^2)\,dy
   \longrightarrow b\sum_i k_i^\alpha .
\end{equation}

If $M_\tau(B)\ge0$, \eqref{eq:jensen} forces
$X_s=s^2I-2sB+K^2\ge0$. Apply \eqref{eq:integral} to the strictly
positive pencil $X_s+\tau I$ with $V=K^2-B^2+\tau I$. Then
\begin{equation}\label{eq:contact}
 N_0=M_\tau(B)+\tau^\sigma I .
\end{equation}
To verify this, first replace $f_\tau(s^2)I$ in the reference term
of $M_\tau$ by $f_\tau((sI-B)^2)$ using diagonalization and
translation. The resulting resolvent difference is bounded, including
the weight, by $C_\tau t^\nu(1+t+s^2)^{-2}$, since the pencils
differ by the constant $K^2-B^2$. This bound is integrable at fixed
$\tau>0$. Integration first in $s$ gives
$c_\sigma\int t^\nu((t+\tau)^{-1/2}I-R_t)\,dt$ for $M_\tau$,
with $R_t$ for the shifted pencil. The scalar normalization supplies
the missing $\tau^\sigma I$ in $N_0$.

\subsection{The two boundary values}
Let $U$ be a real column in $H^1_0([a_0,b_1])$ with $\int UU^*=I$.
For each $\epsilon,\tau>0$ there exist a real lower triangular
$C_0$ and a symmetric path $B$ with
\begin{equation}\label{eq:path}
\begin{gathered}
 A=C_0U,\qquad \epsilon B'=M_\tau(B)-AA^*,\\
 B(a_0)=K,\qquad B(b_1)=-K,\qquad \|B\|\le\kappa .
\end{gathered}
\end{equation}
We give the parity argument from the sign-equivariant construction
of \cite{O2,O3} for clarity about the triangular restriction.

Choose a smooth compactly supported $0\le\zeta\le1$ on symmetric
matrices, invariant under diagonal sign conjugation and one on
$\{\|B\|\le\kappa\}$, using a larger Hilbert--Schmidt ball.
Replace $M_\tau$ by $\theta\zeta M_\tau$ for $0\le\theta\le1$.
The initial problem is globally solvable on the interval by the
Lipschitz bound. Consider the continuous terminal map
$(\theta,C_0)\mapsto B(b_1)+K$. The domain of $C_0$ and the
symmetric target have equal dimension. Row signs $C_0\mapsto S C_0$
act on the target by conjugation. At any zero,
\[
 C_0C_0^*=2\epsilon K+\theta\int_{a_0}^{b_1}\zeta(B)M_\tau(B)\dd .
\]
All zeros therefore form a compact set. If a row vanished, uniqueness
under its sign reflection would decouple that coordinate of $B$.
Its scalar equation starts at $k_i$ and stays there by
$\mu_\tau(0)=0$ and uniqueness, contradicting the terminal value.
Thus the sign action is free on the zero set. At $\theta=0$ the
equation $C_0C_0^*=2\epsilon K$ gives one sign orbit of invertible
diagonal matrices by triangularity. The derivative in $C_0$,
$H\mapsto-(HC_0^*+C_0H^*)/\epsilon$, is invertible there, entry by
entry on the triangular variables.

Suppose there is no zero at $\theta=1$. Choose a bounded invariant
open neighborhood of the projected zeros in the coefficient space
with closure in the free locus. The terminal map has a positive norm
gap on the lateral boundary and the final end. Reparametrize $\theta$
to keep it constant on an initial collar. Approximate the map
uniformly by a smooth one, splice back the initial polynomial on a
smaller collar and average over signs. This preserves the gap for
sufficiently close approximation. Make zero a regular value by an
arbitrarily small equivariant perturbation as follows. Cover the
compact closure by finitely many neighborhoods each disjoint from
its own nontrivial translates. Take smooth bumps in them whose
positive sets cover. Multiply each by every target basis vector
and sum its translates using the target action. These fields span
the target at each point, because only one translate of a given bump
can be active there. Multiply by a smooth scalar in $\theta$ vanishing
on a still smaller initial collar and positive beyond it.
Adding their linear combination with free coefficients gives a
submersion at zeros, by spanning or the initial derivative.
Sard's theorem applied to projection of this zero set to coefficient
parameters gives arbitrarily small regular choices. The zeros now
form a compact one-manifold with free sign action and just one
boundary orbit. Its quotient is a compact one-manifold with exactly
one boundary point, impossible by the interval and circle
decomposition. This proves existence at $\theta=1$.

For this solution each $y=v^*Bv$ with $|v|=1$ has $y'\le0$ on
$|y|>\kappa$ by \eqref{eq:jensen}, also where $\zeta=0$.
An excursion above $\kappa$ cannot start from the left and one
below $-\kappa$ cannot return at the right. This removes the cutoff
and proves \eqref{eq:path}. The integrated equation above bounds
$C_0$ at fixed $\tau$ uniformly in $0<\epsilon\le1$.

\subsection{Passage to contact and to the line}
Put $\mathcal E(A)=\int(|A'|^2+|KA|^2-|A|^{2q})$.
Along \eqref{eq:path} differentiation gives
\[
 (J_\tau(B)+A^*BA)'=2(A')^*BA-
              \epsilon^{-1}\|M_\tau(B)-AA^*\|_{\HS}^2 .
\]
The endpoints of $A$ vanish. Completing the square yields
\begin{equation}\label{eq:penalty}
\begin{aligned}
 \mathcal E(A)&=J_\tau(-K)-J_\tau(K)\\
 &\quad+\int\Big(|A'-BA|^2+\tr((K^2-B^2)AA^*)-|A|^{2q}\\
 &\hspace{85pt}+\epsilon^{-1}\|M_\tau(B)-AA^*\|_{\HS}^2\Big).
\end{aligned}
\end{equation}

First let $\epsilon\downarrow0$ at fixed $\tau$, interval and size,
extracting a convergent subsequence of matrices $C_0$. Values and
derivatives of $A$ converge almost everywhere and $\mathcal E$
converges. The integrands are bounded below by a common constant
since $A,B$ are bounded. At each point of convergence a finite
liminf allows a further subsequence of $B$ converging in the
compact ball along the liminf. The penalty forces $M_\tau(B)=AA^*$.
Thus the limiting integrand is bounded below in the liminf sense by
the minimum of the unpenalized expression over this constraint with
$\|B\|\le\kappa$, using $+\infty$ for an empty fiber.
The minimum is lower semicontinuous in $A,A'$ by compactness.
Fatou gives the integrated lower bound with that minimum.
It is finite almost everywhere, so \eqref{eq:jensen} gives
\[
 |A|^2\le(\kappa^2+\tau)^\sigma-\tau^\sigma\le\kappa^{2\sigma}.
\]
This bounds $\|C_0\|_{\HS}^2=\int |A|^2$ independently of
$0<\tau\le1$ on the fixed interval.

Now take $\tau\downarrow0$ along another convergent subsequence
of coefficient matrices. In the constrained minimum the term
$\tr((K^2-B^2)AA^*)-|A|^{2q}$ differs by $o(1)$ from the left
side of \eqref{eq:integral} with $V=K^2-B^2+\tau I$ and
$N_0=AA^*+\tau^\sigma I$ by \eqref{eq:contact}. The error is
uniform on bounded arguments at this fixed size. For minimizers
along a pointwise liminf take a convergent subsequence in the ball.
The limit satisfies $X_s\ge0$, and at each $t>0$ the resolvents,
inverses and Sylvester solutions converge. Fatou first in $t$
and then in space, with \eqref{eq:boundary}, gives
\begin{equation}\label{eq:finite}
 \mathcal E(C_0U)\ge b\sum_i k_i^\alpha+
        \int\defect_K(C_0U,C_0U').
\end{equation}
The pointwise subsequences in the two steps require no measurable
choice of minimizers. Only the lower semicontinuous minima enter
the integrals.

Finally approximate the actual finite column of line eigenfunctions
in $H^1$ by real compactly supported orthonormal columns $U_l$,
using cutoffs and the inverse square root of the Gram matrix.
Use \eqref{eq:finite} on enclosing intervals with the original $K$.
For large $l$ one has
$\int|CU_l|^{2q}\ge c\|C\|_{\HS}^{2q}$ by uniform convergence of
these norms on the coefficient unit sphere and injectivity for $U$.
The positive quadratic terms are $O(\|C\|_{\HS}^2)$. Nonnegative
action therefore bounds the resulting coefficients for this fixed
list. Extract a limit and apply lower semicontinuity and Fatou along
an almost everywhere convergent subsequence of values and derivatives.
The extension outside each interval costs zero since
$\defect_K(0,0)=0$ by choosing $B=K$. On the true eigenfunctions
orthonormality and the eigenvalue equations give
\[
 \mathcal E(C_0U)=\int (Wz-z^q)-
             \sum_{l\le i}(k_l^2-k_i^2)|(C_0)_{il}|^2 .
\]
Combining with \eqref{eq:finite} proves Lemma~\ref{lem:action}.
Only now may the list be enlarged.

\section{Explicit power bounds}\label{app:power}

We detail the slack in Sections~\ref{sec:weight}--\ref{sec:phase}.
Here $H=h^{-1}$, $\mathcal B=H^{10000q}$ and $N=\lceil10^8q\rceil$.
The constants absorbed in the powers below are independent of the
cell and matrix size.

\begin{enumerate}
\item The discarded fractions are bounded by
$C(H^{1-4\alpha}+H^{2-N/2}+H^{-2})=o(H^{-1})$.
The covering exponent is $5+4\alpha\le17$ and
$CH^{8-N/2}\le\mathcal B^{-4000}$ for large $H$.
Equation~\eqref{eq:young} bounds the $L^p$ error by
$C\mathcal B^{-2000}(CH^{17})^{1/p-1/2}\le\mathcal B^{-900}$.
The norms of $z,W$ in $L^1$ follow by H\"older on length $8H$.
In \eqref{eq:test}, $\int Wz\le CH^{17}$ and the error pairing is
at most $\mathcal B^{-2000}(CH^{17})^{1/2}$. Thus \eqref{eq:rough}
allows two extra powers of $H$ even after fixed constants.
\item With $J=\mathcal B^{300}$, \eqref{eq:hi} costs at most
$2\mathcal B^{-295}$, and the low derivative supremum is at most
$2\mathcal B^{605}$. Squaring the latter on measure
$\mathcal B^{-4000}$ still leaves a bound below $\mathcal B^{-290}$.
The low angular $L^1$ bound costs at most
$2\mathcal B^{20+300+2-2000}$, using
$\|1+|A'|\|_{2,B_2}\le\mathcal B^2$. Pairing with the low derivative
loses at most $\mathcal B^{610}$. The high pairing is bounded by
$\sqrt2\mathcal B^{-295/2+2}\le\mathcal B^{-145}$.
\item On $\Omega$, the reciprocals of $z$, $\sqrt{F_0}$ and the
scalar gap in the proof of Lemma~\ref{lem:angle} are bounded by
$\mathcal B^2$ since $T_0=2000q$. Together with length at most
$\mathcal B$, \eqref{eq:angle} gives
$\|e_1\|_1\le\mathcal B^{-130}$. At the initial point
$z^{-1}\le H^{1/r}$ and $|m|+z\le H^{20}$, so
$a\le H^{30q}$. The first integration in \eqref{eq:phase} costs
at most $2\mathcal B^{3-130}$. The second costs at most
$r\mathcal B^{2-125}+\mathcal B^{2-130}$, using $1/a\le\mathcal B$.
The bounded derivative of $\sech^2$, $a^2\le\mathcal B$ and length
at most $\mathcal B$ give \eqref{eq:candidate}. Returning to physical
scales loses at most $H^{\alpha/2}$ relative to $\lambda^\alpha$.
The remaining fractions $O(h^p+h^{2rp})$ are $o(h)$.
\end{enumerate}

\section*{Acknowledgments and disclosure}
Generative AI tools assisted with drafting, symbolic algebra
cross-checks and exposition under the author's direction.
The author takes full responsibility for the manuscript.

\end{document}